\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\B}{\mathrm{B}}
\newcommand{\Le}{\mathrm{Le}}
\newcommand{\SB}{\mathrm{SB}}
\newcommand{\SLie}{\mathrm{SLe}}
\newcommand{\M}{\mathrm{M}}
\newcommand{\SM}{\mathrm{SM}}
\newcommand{\W}{\mathrm{W}}
\newcommand{\SV}{\mathrm{S}}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\sll}{\mathfrak{sl}}
\newcommand{\pe}{\mathfrak{pe}}
\newcommand{\spe}{\mathfrak{spe}}
\newcommand{\kk}{\mathfrak{k}}
\newcommand{\ggo}{\mathfrak{g}}
\newcommand{\hh}{\mathfrak{h}}
\newcommand{\dd}{\partial}
\newcommand{\eps}{\varepsilon}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\coeff}{\operatorname{coeff}}

\title[Higher Superdimensions and Betti Number Stability]{Higher Superdimensions and Betti Number Stability\\
for Buttin and Odd-Contact Lie Superalgebras}

\newcommand*{\AuthorName}{Ivan Pavlov}
\newcommand*{\AuthorORCID}{0009-0007-8035-9871}
\author[\AuthorName]{\AuthorName\,\orcidlink{\AuthorORCID}}
\hypersetup{pdfauthor={\AuthorName},pdftitle={Higher Superdimensions and Betti Number Stability for Buttin and Odd-Contact Lie Superalgebras}}
\date{}

\begin{document}

\begin{abstract}
We compute the continuous cohomology with trivial coefficients of six series of formal Buttin and odd-contact Lie superalgebras. A translation spectral sequence gives the absolute and relative rings through degree $2n$ in all grades for $\B,\Le,\M$ ($n\ge1$) and in nonnegative grades for the special series ($n\ge2$). In this range and these sectors only the two quotients by constants have positive-degree absolute cohomology, generated by their odd central extension classes. For the contact algebras we compute the rings in the same sectors in every degree. The relative ring has a single Chern relation of degree $2n+2$, and the absolute ring is exterior on one generator of degree $2n+1$. In all grades through degree $n$ we determine the absolute cohomology of the special series by closed forms and a translation-module extension. This gives a Hilbert series for pure Grassmann classes and two classes on the special contact algebra for every odd $n\ge3$. We also determine the exceptional parameters of the Buttin deformations in this range, the pure Grassmann rings in ranks three and four, and the full relative rings in rank one. In every rank the relations among the Chern classes of the Buttin pairs are generated by the products of the top class with the odd-indexed ones, and for the quotients by constants we compute the relative and absolute cohomology of grade zero in all nonpositive standard degrees. It follows that the range $2n$ is sharp for these two quotients in every rank $n\ge2$. For $\SLie(2)$ and $\SB(2)$ we determine the entire absolute and relative rings in grade zero.
\end{abstract}

\maketitle
\raggedbottom

\section{Introduction}

The starting point is Kornyak's computation of trivial-module cohomology for six series of formal Lie superalgebras~\cite{K}. His examples include the top Grassmann character, the extension by constants, and a degree-five class for $\SLie(2)$. The elimination in~\cite[\S3]{K} gives coordinates on cohomology. With trivial coefficients each coordinate evaluates a cocycle on a homology cycle. Reading the same coefficients as a cochain can give a nonzero differential. The companion paper~\cite[\S\S2, 4--7]{Corr} reconstructs normalized representatives and determines the six rank-one cohomology rings.

We ask which of these classes persist as the rank increases. The central extension accounts for the entire positive-degree stable answer in the two quotients. The top character belongs to a family of Berezin integral cocycles whose products determine the negative grades of the special Buttin series through degree $n$. The degree-five cycle is the rank-two instance of a sequence of Cartan cycles in degree $2n+1$. We also use the corrected rank-one absolute classes to compute the full relative rings in Section~\ref{sec:rankone}.

Beyond the stable range the relative Chern classes satisfy relations, beginning with $c_1c_n=0$ for $\B$ and $\Le$. Theorem~\ref{thm:kernel} determines all of them for $\B,\Le,\SB,\SLie$ in every rank $n\ge2$. For the two quotients it also shows that the Chern classes generate everything in bidegree $(0,0)$ and that the extension class satisfies $\omega c_n=0$. This makes the Cartan cycles in degree $2n+1$ nonzero for all $n\ge2$, so the bound $2n$ is sharp there. Corollary~\ref{cor:absolute} gives the absolute cohomology of the two quotients in grade zero in all nonpositive standard degrees.

For the contact pairs the action of the constant function gives a second localization. Theorem~\ref{thm:contact} determines the full rings of $\M(n)$ and the nonnegative grades of $\SM(n)$ for $n\ge2$. The relative ring has one relation, obtained by multiplying the curvature of the $T$ coordinate by the top Chern class of the action on the odd translations, up to sign. The unique positive-degree absolute class in these sectors has degree $2n+1$. For odd $n\ge3$ we also determine grade $-n$ of $\SM(n)$ in every degree.

In rank two the action of $X_1X_2$ pairs functions with divergence-free vector fields. This gives vanishing in all positive standard degrees in grade zero for both special Buttin algebras and leads to their full rings in that grade (Theorem~\ref{thm:special-two}). In higher rank further classes occur in positive standard degree. The sequel~\cite{Pos} studies them for the Buttin pairs by stratifying the local cohomology in the proof of Theorem~\ref{thm:kernel} by the rank of the symmetric matrix of quadratic coordinates. In particular the Chern classes fail to generate bidegree $(0,0)$ for $\B(n)$ with $n\ge3$ and for $\SB(n)$ with even $n\ge4$.

For $\SLie(2)$, Kornyak~\cite{K03} later reported generators in bidegrees $(k,g)=(1,-2)$, $(2,0)$, $(5,0)$ and $(6,4)$. The first two are the character $\chi$ and the extension class $\omega$ below. The class $\delta$ in degree six illustrates that positive grades can contribute beyond our vanishing range.

Our two gradings on generating functions are Kornyak's grade $g$ and the standard degree $w_2$. We index cochains by the \emph{sum of the input degrees}, so a dual cochain has the opposite eigenvalue under the induced action. We write $H^k_{g,w_2}$ when specifying both integers and name the grading when specifying only one. We work over $\C$ with finite-jet cochains, using polynomial chains and their duals in each finite block. All rank calculations in characteristic zero use rational forms of these blocks.

\begin{table}[ht]
\centering
\caption{Chosen reductive subalgebras and scope of Theorem~\ref{thm:stability}. The third column gives necessary conditions for cohomology. Here $H=\sum_i x_iX_i$, $h_n=nT+H$ and $q=g/n$ when $n\mid g$.}
\label{tab:overview}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Family & $\kk$ & Weight constraints & Sector through $2n$\\
\midrule
$\B,\Le$ & $\gl(n)$ & $g=0$ & all\\
$\SB,\SLie$ & $\sll(n)$ & $n\mid g$ & $g\ge0$\\
$\M$ & $\gl(n)\oplus\C T$ & $g=w_2=0$ & all\\
$\SM$ & $\sll(n)\oplus\C h_n$ & $g=nq,\ w_2=-q$ & $q\ge0$\\
\bottomrule
\end{tabular}
\end{table}

Theorem~\ref{thm:stability} gives the rings through degree $2n$ in the sectors of Table~\ref{tab:overview}, starting at rank two for the special series and rank one otherwise. The proof adapts the translation method of Guillemin and Shnider~\cite{GS}. Their Theorem~1 gives a vanishing criterion through the dimension of the translation space for classical Lie algebras. Here a determinant constraint on top translation cohomology doubles that range. For formal vector fields the range $2n$ is due to Gel'fand and Fuks~\cite{GF}. As reported in~\cite[\S1]{GS}, Shnider's thesis covers the doubled range for the other series considered there except the divergence-free and contact algebras, and Fuks~\cite[after Theorem~2.2.17]{Fuks} expected it for all of them. Our argument also recovers the case of $\W(n)$, with $U=V^*$ in the proof of Lemma~\ref{lem:inv}. In the special series the dual translation modules need not be free. Their lower Koszul cohomology determines the absolute groups in all grades through degree $n$ (Theorems~\ref{thm:SB} and~\ref{thm:SM}, Corollary~\ref{cor:pure}).

For comparison, the local calculation for unrestricted vector fields on affine superspace $W(m|n)$ was completed by Pimenov~\cite{P1,P2}, following earlier work including Astashkevich and Fuchs~\cite{AF}. The choice to include translations matters here. For polynomial polyvectors of total degree at least two, Kontsevich's stable trivial-coefficient theorem as stated in~\cite[Theorem~1]{Will} includes graph cohomology~\cite{Kon}. That subalgebra omits the constants and all linear functions. For a different stability problem concerning derivations of free algebras over operads, including divergence-free derivations, see Dotsenko~\cite{Dot}.

Section~\ref{sec:structure} gives the grading reductions and the relative pairs. After the stable calculation, Section~\ref{sec:graphs} develops invariant graphs for finite-rank computations. Section~\ref{sec:non-truncation} detects Chern polynomials and their products with $\omega$ and determines the relations by localization at the odd translations and, for the contact pairs, at the constant function. Section~\ref{sec:unstable} treats Cartan cycles, the odd center, contact products, the pure Grassmann rings and the special Buttin algebras in rank two. Section~\ref{sec:verification} gives the computational methods for the finite-rank tables and Remark~\ref{rem:contact-bounds}. Section~\ref{sec:open} lists open questions.

\section{Bigradings, Reductive Reduction, and Universal Internal Grading for \texorpdfstring{$\SM(n)$}{SM(n)}}
\label{sec:structure}

\subsection{Definitions and parity conventions}\label{sec:conventions}

Fix $n \ge 1$. Consider even indeterminates $x_1, \dots, x_n$ and odd (Grassmann) indeterminates $X_1, \dots, X_n$ (plus one additional odd indeterminate $T$ for the odd-contact series). A generating monomial is written canonically as $f = T^c x^\alpha X_{i_1}\cdots X_{i_b}$ with $c \in \{0,1\}$, $\alpha = (\alpha_1,\dots,\alpha_n) \in \Z_{\ge 0}^n$, and $1 \le i_1 < \dots < i_b \le n$. Write $a = |\alpha| = \sum_{i=1}^n \alpha_i$ and $b = \deg_X f$. Write $\beta_i$ for the indicator of $X_i$ in the monomial, so $X^\beta=X_{i_1}\cdots X_{i_b}$. The function parity $p_{\mathrm{fn}}(f)=(c+b)\bmod 2$ determines the shifted Lie superalgebra parity
\[
 |f| = (c + b + 1) \bmod 2.
\]
In low ranks $x,y,z$ and $X,Y,Z$ denote successive even and odd coordinates. All odd partial derivatives $\dd/\dd T$ and $\dd/\dd X_i$ are left derivatives (so $\dd_{X_i}(T g) = -T\,\dd_{X_i} g$). Following~\cite{K}, define the Euler operator $E = \sum_{i=1}^n (x_i \dd_{x_i} + X_i \dd_{X_i})$, the odd Laplacian $\Delta = \sum_{i=1}^n \dd_{x_i}\dd_{X_i}$, and $\delta(f) = (2 - E)f$. We use the following six Lie superalgebras of formal power series, evaluated grade by grade on polynomial generating functions.
\begin{itemize}
 \item \textbf{Buttin $\B(n)$} ($c=0$) with bracket
 \[
  \{f, g\}_{Bb} = \sum_{i=1}^n \left(\frac{\dd f}{\dd x_i}\frac{\dd g}{\dd X_i} + (-1)^{p_{\mathrm{fn}}(f)}\frac{\dd f}{\dd X_i}\frac{\dd g}{\dd x_i}\right),
 \]
 and its centerless quotient $\Le(n) = \B(n)/\langle 1 \rangle$.
 \item \textbf{Special Buttin $\SB(n) = \ker(\Delta) \subset \B(n)$} and $\SLie(n) = \SB(n)/\langle 1 \rangle$.
 \item \textbf{Odd contact $\M(n)$} with bracket
 \[
  \{f, g\}_{Mb} = \delta(f)\frac{\dd g}{\dd T} + (-1)^{p_{\mathrm{fn}}(f)}\frac{\dd f}{\dd T}\delta(g) - \{f, g\}_{Bb},
 \]
 and \textbf{Special odd contact $\SM(n) = \ker\bigl((1 - E)\dd_T - \Delta\bigr) \subset \M(n)$}.
\end{itemize}
The corresponding vector-field terminology is odd Hamiltonian ($HO$) for $\Le$, special odd Hamiltonian ($SHO$) for the divergence-free series, and odd contact ($KO$) for $\M$. The special contact algebra is a member of the $SKO$ family. We always use the full kernels above, since passing to a derived ideal can remove a character.

We use the super Chevalley--Eilenberg differential and chain boundary conventions of~\cite[\S3.1]{Corr}. In particular, on chains in $\Lambda_s^k \ggo$, adjacent odd elements commute symmetrically while all other adjacent transpositions introduce a minus sign. In the shuffle cup product we use the super-exterior sign of the permutation of the inputs and evaluate the two factors in order. For homogeneous chains $v_1 \wedge \dots \wedge v_k$, we denote the sums of monomial degrees by $A = \sum_{r=1}^k a_r$, $B = \sum_{r=1}^k b_r$, and $C = \sum_{r=1}^k c_r$. These counts refer to individual monomial terms. On a homogeneous contact lift only $A+C$ and $B+C$ need be fixed.

\subsection{Conserved bigradings and divisibility vanishing}

The bracket preserves the two gradings $g=a-b$ and $w_2=a+b+2c-2$ additively. Both $\Delta$ and $\dd_T$ shift $(g,w_2)$ by $(0,-2)$, so their homogeneous divergence constraints have bigraded kernels.

\begin{proposition}[Bigrading and divisibility vanishing]\label{prop:divisibility}
All six Lie superalgebras are $\Z \times \Z$-bigraded by $(g, w_2)$. The following restrictions hold.
\begin{enumerate}
 \item In $\B(n)$ and $\Le(n)$, the even element $H = \sum_{i=1}^n x_i X_i$ acts diagonally with eigenvalue $-g(f)$, so $H^*(\B(n)) = H^*_{g=0}(\B(n))$ and $H^*(\Le(n)) = H^*_{g=0}(\Le(n))$. In the $g = 0$ sector, $A = B = M$, $w_2 = 2(M - k) = 2p$ is even, and chain parity is $p \bmod 2$.
 \item In $\M(n)$, both $H_1 = \sum_{i=1}^n x_i X_i$ (eigenvalue $g$) and $H_2 = T$ (eigenvalue $w_2$) are internal grading elements. Hence all cohomology of $\M(n)$ satisfies $g = 0$ and $w_2 = 0$, equivalently $A = B = k - C \le k$, and is purely even ($|v_1\wedge\dots\wedge v_k| \equiv B + C + k = 2k \equiv 0 \pmod 2$).
 \item In $\SB(n)$ and $\SLie(n)$ for $n \ge 2$, the Cartan subalgebra $\hh = \mathrm{span}\{x_i X_i - x_n X_n : 1 \le i \le n-1\} \subset \sll(n)$ acts diagonally with finite-dimensional weight spaces in every $(k, g)$-cochain block. Consequently,
 \[
  H^k_g(\SB(n)) = 0 \quad\text{and}\quad H^k_g(\SLie(n)) = 0 \qquad \text{whenever } n \nmid g.
 \]
\end{enumerate}
\end{proposition}

\begin{proof}
Items (1) and (2) follow immediately from $\{x_i X_i, f\}_{Bb} = (\beta_i - \alpha_i)f$, $\{T, f\}_{Mb} = (a + b + 2c - 2)f$, and the Cartan homotopy $d\iota_h + \iota_h d = \mathcal{L}_h$ (since $g(f) \ge -n$ ensures finite-dimensionality of $C^k_g$ for every $k, g$). For (3), the basis element $h_i = x_i X_i - x_n X_n \in \SB(n)$ acts on a monomial with eigenvalue $(\beta_i - \alpha_i) - (\beta_n - \alpha_n)$. Annihilation by all $h_i$ on a $k$-chain forces $\sum_{r=1}^k (\alpha_{r,i} - \beta_{r,i}) = q$ independent of $i \in \{1,\dots,n\}$ for some $q \in \Z$. Summing over $i$ yields $g = \sum_{r,i}(\alpha_{r,i} - \beta_{r,i}) = nq \equiv 0 \pmod n$.
\end{proof}

\subsection{Universal internal grading element and module structure of \texorpdfstring{$\SM(n)$}{SM(n)}}

In~\cite[\S4.1]{K}, Kornyak asserted that no good grading provides an internal grading element with finite-dimensional zero-grade cochain spaces for the special subalgebras. The element $\frac12(T+xX)$ for $\SM(1)$ in~\cite[\S6]{Corr} extends to every rank as follows.

\begin{theorem}[Universal internal grading and selection rules for $\SM(n)$]\label{thm:SM-grading}
For every $n \ge 1$, the even element
\[
 h_n = nT + \sum_{i=1}^n x_i X_i
\]
lies in $\SM(n)_{\bar{0}}$ and acts diagonally on every monomial $T^c x^\alpha X^\beta$ with eigenvalue
\[
 \lambda_n(c, a, b) = (n + 1)a + (n - 1)b + 2n(c - 1) \ge -2n.
\]
For every $n \ge 1$ and $k \ge 0$, the zero-weight cochain space $C^k_{\lambda_n=0}(\SM(n))$ is finite-dimensional, and $H^k(\SM(n)) = H^k_{\lambda_n=0}(\SM(n))$. Moreover, for $n \ge 2$, $\sll(n)$-invariance in the zero-weight block forces $g = A - B = nq$ ($q \in \Z$) together with
\begin{equation}\label{eq:SM-selection}
 A + C = k + \frac{n-1}{2}\,q, \qquad B + C = k - \frac{n+1}{2}\,q, \qquad w_2 = -q.
\end{equation}
These equations imply three restrictions.
\begin{enumerate}
 \item $(n - 1)q$ is even, so $q$ must be even whenever $n$ is even.
 \item $-\dfrac{2k}{n - 1} \le q \le \dfrac{2k}{n + 1}$.
 \item For all $n > 2k + 1$, the only admissible sector is $q = 0$, in which $A = B = k - C \le k$ and $w_2 = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Compute $(1 - E)\dd_T h_n - \Delta h_n = (1 - E)(n) - \sum_{i=1}^n 1 = n - n = 0$, so $h_n \in \SM(n)$. Since $\{T, f\}_{Mb} = (a + b + 2c - 2)f$ and $\{\sum x_i X_i, f\}_{Mb} = -\{\sum x_i X_i, f\}_{Bb} = (a - b)f$, the adjoint eigenvalue of $h_n$ is
\[
 n(a + b + 2c - 2) + (a - b) = (n + 1)a + (n - 1)b + 2n(c - 1).
\]
This equals $\lambda_n \ge -2n$ on every monomial, and takes the same value on $f_0$ and $T\Delta f_0$ (which lowers $a, b$ by $1$ and raises $c$ by $1$). For $n \ge 2$, both $n+1$ and $n-1$ are strictly positive, so every $\lambda_n$-weight space is finite-dimensional. For $n=1$, $\lambda_1=2(a+c-1)$ and $b\le1$, so at most four ambient monomials have any one weight. Since $\lambda_n \ge -2n$, any $k$-chain with $\sum \lambda_n = 0$ has $\lambda_n(r) \le 2n(k - 1)$ on each factor, so $C^k_{\lambda_n=0}(\SM(n))$ is finite-dimensional and carries all cohomology by Cartan's homotopy.

For $n \ge 2$, $\sll(n)$-invariance forces $A - B = nq$ as in Proposition~\ref{prop:divisibility}. Substituting $A = B + nq$ into $\sum \lambda_n = (n+1)A + (n-1)B + 2n(C - k) = 0$ yields $2n B + n(n+1)q + 2n(C - k) = 0$. Dividing by $n$ gives $2(B + C) = 2k - (n+1)q$, and adding $2(A - B) = 2nq$ gives $2(A + C) = 2k + (n-1)q$, whence $w_2 = A + B + 2C - 2k = -q$. Non-negativity of $A, B, C$ and integrality of $A + C$ yield (1)--(3).
\end{proof}

Write $P_{a,b} = S^a V^* \otimes \Lambda^b V$ for the space of $(T\text{-free})$ polynomials of bidegree $(a, b)$, where $V = \mathrm{span}\{X_1,\dots,X_n\}$ is the standard $\gl(n)$-module and $V^* = \mathrm{span}\{x_1,\dots,x_n\}$ is its dual. Define $\Delta^* f = (\sum_{i=1}^n x_i X_i) f$. In the next proposition $\gl(n)$ acts externally by change of variables, fixing $T$.

\begin{proposition}[External module structure]\label{prop:SM-iso}
On $P_{a,b}$, the anticommutator of $\Delta$ and $\Delta^*$ satisfies
\begin{equation}\label{eq:Delta-anticomm}
 (\Delta\Delta^* + \Delta^*\Delta)\big|_{P_{a,b}} = (n + a - b)\,\mathrm{Id}_{P_{a,b}}.
\end{equation}
For $n\ge2$ there is an isomorphism $\SM(n)\cong\B(n)$ of $(g,w_2)$-bigraded supermodules for this external action. In particular their $\kk$-invariant cochain dimensions coincide in bidegree $(0,0)$ in every cohomological degree.
\end{proposition}

\begin{proof}
Direct expansion on $f = x^\alpha X^\beta$ gives
\[
 \Delta(x_j X_j f) = (1 + x_j\dd_{x_j} - X_j\dd_{X_j})f - x_j X_j \Delta f.
\]
Summing over $j = 1,\dots,n$ yields~\eqref{eq:Delta-anticomm}. Now write $f = f_0 + T f_1 \in \M(n)$. The defining equation $(1 - E)\dd_T f - \Delta f = 0$ splits into $\Delta f_1 = 0$ and $(1 - E)f_1 = \Delta f_0$.
\begin{itemize}
 \item For $a + b \neq 3$, $E(\Delta f_0)=(a+b-2)\Delta f_0$, so every $f_0 \in P_{a,b}$ lifts uniquely in its bidegree to $f_0 + \frac{1}{3-a-b} T\Delta f_0 \in \SM(n)$ (with $\Delta f_1 = 0$ automatic since $\Delta^2 = 0$), preserving parity, $\gl(n)$-weights, and $w_2 = a + b - 2$.
 \item For $a + b = 3$, the $w_2=1$ component of $\SM(n)$ consists of $\bigoplus_{a+b=3} \ker(\Delta|_{P_{a,b}})$ together with the $2n$-dimensional space $T P_{1,0} \oplus T P_{0,1}$ (elements $T x_i$, even, and $T X_i$, odd, which also have $w_2 = 1$).
\end{itemize}
By~\eqref{eq:Delta-anticomm}, $\Delta\colon P_{2,1} \to P_{1,0}$ is surjective for all $n \ge 1$ ($n + 1 - 0 > 0$), while $\Delta\colon P_{1,2} \to P_{0,1}$ is surjective if and only if $n \ge 2$ ($n + 0 - 1 = n - 1 > 0$). Thus for every $n \ge 2$, $P_{2,1} \cong \ker(\Delta|_{P_{2,1}}) \oplus P_{1,0}$ and $P_{1,2} \cong \ker(\Delta|_{P_{1,2}}) \oplus P_{0,1}$ as $\gl(n)$-modules, matching $T P_{1,0} \oplus T P_{0,1}$ with identical parity and $w_2 = 1$. At $n = 1$, $P_{1,2} = 0$, leaving the unpaired odd element $TX \in T P_{0,1}$.
The lift and the splitting preserve the external action since $\Delta$ and $\Delta^*$ are equivariant. On total bidegree $(0,0)$ both internal centers act trivially and the traceless actions agree after identifying the contact generators with their negatives. This proves the dimension assertion. An isomorphism of bigraded modules intertwining the two internal centers is impossible. On the line of constants $H$ has weight zero in $\B(n)$ whereas $h_n$ has weight $-2n$ in $\SM(n)$.
\end{proof}

\subsection{Reductive reduction and relative cohomology}\label{sec:relative}

Let $\kk$ be the reductive subalgebra in Table~\ref{tab:overview}. In the Buttin bracket $x_aX_b$ acts as the matrix unit $E_{ba}$ on $V$. In the contact bracket use $-x_aX_b$ for $E_{ba}$ in $\M$, and $-(x_aX_b+\delta_{ab}T)$ for $E_{ba}$ in $\SM$. The latter assignment is a Lie algebra isomorphism onto $\sll(n)\oplus\C h_n$ since $T$ commutes with the linear fields and trace vanishes on commutators. The scalar matrix corresponds to $-h_n$. The word reductive refers here to a choice of subalgebra acting semisimply in every graded block. For example, the linear $\gl(n)$ in $\Le(n)$ is contained in the larger projective algebra generated by $X_i,x_iX_j,x_iH$.

Each element of $\kk$ acts trivially on homology and cohomology by Cartan homotopy. Taking invariants is exact on our completely reducible blocks, hence
\begin{equation}\label{eq:k-inv}
 H^*(\ggo) \cong H^*(C^*(\ggo)^{\kk}), \qquad
 H_*(\ggo) \cong H_*(C_*(\ggo)^{\kk}).
\end{equation}
The relative cochains are the invariant forms on $\ggo/\kk$. Dually one may use invariant exterior chains on that quotient, with the projected boundary. Indeed the natural map from invariants to coinvariants is an isomorphism on these blocks. The Hochschild--Serre filtration gives~\cite[Ch.~1]{Fuks}
\begin{equation}\label{eq:HS}
 E_2^{r,s}=H^r(\ggo,\kk)\otimes H^s(\kk)\Longrightarrow H^{r+s}(\ggo).
\end{equation}
Here the coefficient modules in the filtration are semisimple in each block, so only their trivial summands contribute to $\kk$-cohomology. The primitive degrees of $H^*(\gl(n))$ are $1,3,\dots,2n-1$, with degree one omitted for $\sll(n)$ and an extra degree one for the factor $\C T$ of $\M(n)$.

Fix the $\kk$-equivariant projection $\pi$ onto the even part of standard degree zero. On its kernel put $R(f,g)=\pi[f,g]$, choosing the sign of the curvature this way throughout. The coefficients of $\det(I+tR)$ for the matrix component define the relative Chern classes $c_j$ of degree $2j$. Write $c_T$ for the scalar $T$ component in $\M$. These forms are closed by the Bianchi identity, which follows here by applying $\pi$ to Jacobi on horizontal inputs. Their classes are independent of the equivariant splitting by Chern--Weil transgression. With suitable choices of exterior generators $h_{2j-1}$, the transgression $d_{2j}(h_{2j-1})$ is represented by $c_j$ on that page, modulo earlier images. The extra generator $h_T$ transgresses to $c_T$. All these classes have $(g,w_2)=(0,0)$.

For clarity, the transgression can be obtained directly using the matrix-valued projection form $\pi$. Put $F_s=s\,d\pi+s^2\pi\wedge\pi$. Equivariance gives $F_1=-R$ extended by zero on vertical inputs. For a polarized invariant polynomial $P$ of degree $j$, the Bianchi identity for $s\pi$ and invariance give
\[
 \frac{d}{ds}P(F_s,\ldots,F_s)=j\,dP(\pi,F_s,\ldots,F_s).
\]
Integrating from zero to one gives a primitive of $(-1)^jP(R,\ldots,R)$ on the absolute complex. On $\kk$, $F_s=(s^2-s)\pi\wedge\pi$, so for the trace power the primitive restricts to a nonzero multiple of the alternating trace generator. Newton's identities replace the trace power by $c_j$ modulo products of lower Chern classes, giving the stated choice of normalization.

\section{Cohomology in an explicit range}\label{sec:stability}

Following~\cite[\S4.3]{Corr}, let $\sigma$ lift each class modulo constants to its representative with zero constant term. Write $\omega(a,b)=-\operatorname{const}[\sigma a,\sigma b]$ for the odd cocycle of the extension by constants, normalized by
$\omega(X_i,x_i)=1$. It has degree two and bidegree $(0,-2)$, and $\omega^2=0$ by parity. Equality through a degree includes all products of total degree at most that bound.

\begin{theorem}[Stable cohomology]\label{thm:stability}
Take $n\ge1$ for $\B,\Le,\M$ and $n\ge2$ for $\SB,\SLie,\SM$. Through degree $2n$ the absolute and relative rings in the indicated sectors are as follows.
\[
\begin{array}{ccll}
 L & \text{sector} & H^*(L) & H^*(L,\kk) \\
 \hline
 \B & \text{all} & \C & \C[c_1,\ldots,c_n]\\
 \Le & \text{all} & \Lambda(\omega) & \C[c_1,\ldots,c_n]\otimes\Lambda(\omega)\\
 \M & \text{all} & \C & \C[c_T,c_1,\ldots,c_n]\\
 \SB & g\ge0 & \C & \C[c_2,\ldots,c_n]\\
 \SLie & g\ge0 & \Lambda(\omega) & \C[c_2,\ldots,c_n]\otimes\Lambda(\omega)\\
 \SM & q\ge0 & \C & \C[c_1,\ldots,c_n]
\end{array}
\]
The relative maps are Chern--Weil maps, with the same central cocycle where applicable. In particular $c_n\ne0$ and relations in the indicated polynomial generators start no earlier than degree $2n+2$.
\end{theorem}

\begin{corollary}\label{cor:restriction}
Restriction from rank $n+1$ to $n$ is an isomorphism through degree $2n$ in these sectors. For $\SM$ it is an isomorphism in all sectors through degree $k$ if $n>2k+1$.
\end{corollary}
\begin{proof}
Inclusion of generating functions preserves the equations and the pairs. Even in $\SM$, each matrix unit $-(x_aX_b+\delta_{ab}T)$ is unchanged. The old scalar maps to a block identity, which need not be central in the larger matrix algebra. The projections commute with inclusion, so the determinant restricts by adjoining a zero row and column to the curvature. The scalar contact class and the extension class also restrict compatibly. For the last assertion apply~\eqref{eq:SM-selection} to the degree in question, also on relative cochains.
\end{proof}

\subsection{The translation complex}

We adapt the Koszul argument of Guillemin and Shnider~\cite[\S2]{GS}. For $L=\B,\M,\SB,\SM$ put $A=\langle X_1,\ldots,X_n\rangle$ in this section, an abelian even subalgebra, and use the finite-jet dual $L^*$. Externally $A=V$.

\begin{lemma}\label{lem:ss}
There is a multiplicative spectral sequence
\[
 E_1^{i,j}=H^j(A;\Lambda_s^i L^*)^{\kk}
 \Longrightarrow (\Lambda A^*)^{\kk}\otimes H^*(L),
 \qquad d_r\colon E_r^{i,j}\longrightarrow E_r^{i+r,j-r+1}.
\]
The first factor of the target is $\C$, with one extra summand $\Lambda^n A^*$ for $\SB$.
\end{lemma}
\begin{proof}
For the adjoint action of $A$ the map $(a,l)\mapsto(a,a+l)$ identifies $A\ltimes L$ with the direct sum $A\oplus L$. Indeed the second bracket becomes $[a,l']-[a',l]+[l,l']$. This identification respects the simultaneous action of $\kk$ and the bigrading. Filter the semidirect product cochains by at least $i$ inputs from $L$. The differential preserving $i$ computes $A$-cohomology with the displayed coefficients. Invariants are exact in each finite block, and $\kk$ acts trivially on $H^*(L)$ by Cartan homotopy. The only possible positive-degree exterior invariant under $\sll(n)$ is the volume form. It has nonzero scalar weight for $\B,\M$, and $h_n$ acts on $A$ by $-(n+1)$ for $\SM$. The filtration is finite in each total degree.
\end{proof}

The Koszul complex of $A$ gives $H^n(A;N)=N_A\otimes\Lambda^n A^*$, with $N_A=N/AN$, and $H^j(A;N)=0$ for $j<n$ if $N$ is free over $S(A)$. A free factor suffices in any tensor product with diagonal action. Indeed the change from multiplication by $z_i$ to $z_i+D_i$, where $D_i$ act on the other factors, is conjugation by the invertible substitution $f(z)v\mapsto f(z+D)v$. We can pass to super-exterior summands by the signed averaging idempotent.

\begin{lemma}\label{lem:inv}
For $i>0$ the rows $j<n$ vanish for $\B,\M$. For all four families the row $j=n$ in grades $g\ge0$ vanishes for $1\le i\le n$.
\end{lemma}
\begin{proof}
For $\B,\M$ the dual is $S(V)\otimes U$ as a translation module with external linear action, where $U$ is a sum of exterior powers of $V^*$ with the appropriate parities. Indeed $\operatorname{ad} X_i=-\dd_{x_i}$ for $\B$, and evaluation at zero freely generates the dual in the even variables. For $\M$,
\[
 \operatorname{ad}X_i=\dd_{x_i}+X_i\dd_T
 =e^{-H\dd_T}\dd_{x_i}e^{H\dd_T}.
\]
The conjugation preserves both gradings and commutes with linear changes of variables. This proves the first assertion.

In the tensor power, coinvariants set the sum of the $i$ copies of the polynomial variables to zero. The top row before taking invariants thus comes from
\[
 S(V\otimes\C^{i-1})\otimes U^{\otimes i}\otimes\det(V)^{-1}.
\]
By the Cauchy formula each $S_\lambda V$ in the first factor has at most $i-1$ rows. The external scalar on cochains has weight $g$, including the $A$ inputs. An $\sll(n)$-invariant of grade $nq$ therefore requires a copy of $S_\lambda V$ in
$(\det V)^{1+q}\otimes (U^*)^{\otimes i}$. For $q\ge0$ every such partition has $n$ rows, forcing $i\ge n+1$. The special duals are equivariant quotients of the ambient duals. Taking coinvariants is right exact, and taking the prescribed weights and traceless invariants is exact.
\end{proof}

Thus $\B,\M$ have no positive absolute cohomology through $2n$. We next calculate the lower rows for the special families.

\subsection{Closed forms and the special Buttin algebra}

Put $K_b=\ker\Delta$ in $P_{\bullet,b}$, using formal coefficients. Contraction of a $b$-vector with a volume form identifies $K_b$ with the closed $(n-b)$-forms up to a determinant twist, since $\Delta$ becomes the de Rham differential up to sign. Write $Z_p$ for the finite-jet dual of closed $p$-forms. Thus $K_b^*\cong Z_{n-b}\otimes(\det V)^{-1}$, suppressing parity.

\begin{lemma}\label{lem:shift}
For $j<n$ and diagonal translations,
\[
 H^j(A;Z_{p_1}\otimes\cdots\otimes Z_{p_i})
 \cong\Lambda^{j-\sum p_s} A^*,
\]
where negative exterior powers mean zero. Representatives can be taken on constant coefficients.
\end{lemma}
\begin{proof}
Dualizing the formal Poincar\'e lemma gives
$0\to Z_p\to(\Omega^{p-1})^*\to Z_{p-1}\to0$ for $p\ge1$, with free middle term and $Z_0=\C$. Tensoring with the remaining factors and using the connecting map lowers the required cohomological degree by one at each step. The connecting map lifts a constant-coefficient functional and applies one translation, raising its jet order by one. The injection dual to exterior differentiation itself raises the order by one. Hence the resulting functional on closed forms again has order zero. Equivalently, the connecting maps preserve jet order after these two shifts.
\end{proof}

For the next result use the BV integral cocycles $F_j$ defined and proved closed in Lemma~\ref{lem:top} below, with $F_1=\chi$. They are supported on pure Grassmann inputs.

\begin{theorem}\label{thm:SB}
For $n\ge2$ and $0\le k\le n$ a basis of $H^k(\SB(n))$ consists of
\[
 F_{k_1}\cdots F_{k_r},\qquad 1\le k_1\le\cdots\le k_r,\qquad \sum k_s=k,
\]
with strict inequalities for odd $n$, including the empty product in degree zero. The bidegree is $(-rn,rn-2k)$. In grades $g\ge0$ the only class through degree $2n$ is the unit. In the spectral sequence of Lemma~\ref{lem:ss} the rows $j<n$ in columns $i>0$ have grade $-ni$.
\end{theorem}
\begin{proof}
For $j<n$ Lemma~\ref{lem:shift} leaves a traceless invariant only for $j=\sum p_s$. For one factor the invariant $t_p\in E_1^{1,p}$ pairs $p$ translations and the constant part of a vector of $X$-degree $n-p$ by the volume form. This is the component with one $L$ input of the pullback of $F_{p+1}$ along $(a,l)\mapsto a+l$. The component with no $L$ inputs vanishes unless $p=n-1$, when we subtract that multiple of the volume form pulled back from $A$. Thus each $t_p$ lifts to a total cocycle.

For a fixed multiset of the $p_s$ there is at most one invariant after super-antisymmetrization. Its candidate is the product of the $t_{p_s}$. A factor has degree $p+1$ and parity $n-p+1$, so repeated factors vanish for odd $n$. Otherwise, choose disjoint index sets of sizes $p_s$ and use their union for the translation slots, with the complementary Grassmann monomials in the $L$ slots. Only the matching assignments contribute, and permutations of equal factors add. The value cannot be a vertical boundary since translations kill constant-coefficient inputs. These products therefore span the lower rows and lift to cocycles. They have grade $-ni$ in column $i$. No incoming differential from the top row can reach total degree $\le n$, and the extra volume class at $(0,n)$ accounts for the extra target factor in Lemma~\ref{lem:ss}. Restricting the lifted products back to $L$ gives exactly the stated basis. For nonnegative grades apply Lemma~\ref{lem:inv} to the remaining row.
\end{proof}

\subsection{Insertion of the odd center}\label{sec:insertion}

For $L=\B,\SB$ and $\bar L=L/\C1$, insertion $\iota$ of $1$ in the first slot gives an exact sequence
\[
 0\longrightarrow C^*(\bar L)\longrightarrow C^*(L)
 \xrightarrow{\iota} C^{*-1}(L)\longrightarrow0 .
\]
Here the target has shifted parity, weight and differential. In the polynomial coordinate $u$ dual to $1$, insertion differentiates divided powers. It preserves $g$ and raises $w_2$ by two. The connecting image of the unit is $\omega$, with the chosen sign. The same sequence holds relatively since the splitting by zero constant term is $\kk$-equivariant. This proves the absolute quotient assertions of Theorem~\ref{thm:stability}.

\begin{corollary}\label{cor:pure}
For $n\ge2$ and $1\le k\le n$, the negative grades of $H^k(\SLie(n))$ consist entirely of pure Grassmann classes. Pullback identifies them with the kernel of insertion on the positive-length monomials of Theorem~\ref{thm:SB}. For $r\ge1$ and $\epsilon=n\bmod 2$,
\[
 \sum_{k\ge0}\dim H^k_{g=-rn}(\SLie(n))\,t^k
 \equiv\frac{t^{r+\epsilon r(r-1)/2}}{\prod_{i=2}^{r}(1-t^i)}
 \pmod {t^{n+1}} .
\]
\end{corollary}
\begin{proof}
The shuffle convention gives $\iota F_j=(-1)^n F_{j-1}$ with $F_0=0$, and passing the insertion across any $F_j$ gives $(-1)^n$. To keep the two gradings straight, send a divided monomial $\prod_s z_s^{j_s-1}/(j_s-1)!$ to
\[
 (-1)^{n\sum_s s j_s} F_{j_1}\cdots F_{j_r}.
\]
Interchanging neighbors of indices $a,b$ changes the cup product by $(-1)^{n(1+a+b)}$. With the prefactor the sign is $(-1)^n$. Thus this map identifies the symmetric or alternating polynomials, respectively, with the indicated span, and intertwines $\sum_s\dd_{z_s}$ with $\iota$. This is a vector space identification at fixed $r$.

Differentiation in the mean coordinate is onto in each degree for $r>0$, by integration holding the centered variables fixed. Hence the cokernel from $H^{k-1}(L)\to H^{k-2}(L)$ in the long exact sequence contributes only $\omega$ at $r=0$. All terms are supported on pure inputs, where coboundaries vanish. Consequently a product combination in the kernel vanishes on insertion already as a cochain and descends to the quotient. The kernel consists of polynomials in the centered elementary symmetric functions of degrees $2,\dots,r$, multiplied in the alternating case by the Vandermonde determinant. Adding $r$ to the polynomial degree gives the formula.
\end{proof}

The same translation operator already occurs in rank one~\cite[Proposition~5.1]{Corr}. There the boundary on a word with the even input $X$ and $r$ odd polynomial inputs differentiates a symmetric polynomial in the common translation direction. Its kernel counts homology at fixed chain length $r+1$ by polynomial degree. Here the operator is insertion on cocycles with $r$ factors, polynomial degree $k-r$, and a parity-dependent symmetry. This explains the common denominator and the extra Vandermonde factor in odd rank.

For example, the $r=2$ series starts with $t^3/(1-t^2)$ in odd rank and $t^2/(1-t^2)$ in even rank, truncated after degree $n$. In odd ranks $n\ge5$ the degree-five line is represented by $F_1F_4+F_2F_3$. Insertion gives opposite multiples of $F_1F_3$ and $F_2^2=0$. For every even $n\ge4$ the coefficient of $t^n$ gives a nonzero class at $(k,g,w_2)=(n,-2n,0)$.

\subsection{Special contact fields and the Buttin deformations}\label{sec:deformations}

The parameter in the divergence equation can be kept throughout the proof. In the notation of Leites and Shchepochkina~\cite{LS}, for $n\ge2$ write
\[
 L(s)=\ker\big((s-E)\dd_T-\Delta\big)\subset\M(n),
 \qquad \lambda=\frac{2}{n-s}.
\]
This is $\mathfrak b_\lambda(n)$, with $\lambda=\infty$ at $s=n$. In particular $\SM(n)=L(1)$ has $\lambda=2/(n-1)$. The remaining parameter $\lambda=0$ gives the $T$-free Buttin algebra. Use $\sll(n)$ and $nT+sH$ for the invariant calculation, so $w_2=-sq$.

\begin{lemma}\label{lem:SMext}
Write $f=f_0+Tf_1$. For $0\le b<n$ take the summand $L_b$ with $X$-degrees $b+1,b$ in $f_0,f_1$, respectively. As an extension of $K_b$ by $K_{b+1}$ for translations and the external linear action, it has class $n+s-2b$ times that of
\[
 0\longrightarrow K_{b+1}\longrightarrow P_{\bullet,b+1}
 \xrightarrow{\Delta} K_b\longrightarrow0 .
\]
In particular $L_b^*$ is free over $S(A)$ unless $n+s=2b$, when the extension splits.
\end{lemma}
\begin{proof}
Here $\Delta f_1=0$ and $\Delta f_0=(s-E)f_1$. The summand with $f_0$ of $X$-degree zero has free dual. The only possible remaining summand is $\C T\theta_n$ at $s=n$, since $\theta_n=X_1\cdots X_n$ is closed and outside the image of $\Delta$.

On $f_1\in K_b$ of $x$-degree $a$ put $m=n+a-b$ and $e=a+b$. By~\eqref{eq:Delta-anticomm}, $S(f_1)=Hf_1/m$ is an equivariant section of $\Delta$. With $\dd_i=\dd_{x_i}$ its translation defect $\eta_i=\dd_iS-S\dd_i$ satisfies
\[
 m\eta_i(f_1)=X_i f_1-S(\dd_i f_1).
\]
This also holds for $m=1$, when $\dd_i f_1=0$. Now lift by $\sigma(f_1)=(s-e)S(f_1)+Tf_1$. Its defect is
\[
 (\dd_i+X_i\dd_T)\sigma(f_1)-\sigma(\dd_i f_1)
 =(s-e)\eta_i(f_1)-S(\dd_i f_1)+X_i f_1
 =(n+s-2b)\eta_i(f_1).
\]
These defects are the off-diagonal blocks of the translation action in the chosen splittings. A nonzero scalar can be absorbed by rescaling the kernel, giving the free dual of $P_{\bullet,b+1}$.
\end{proof}

\begin{theorem}\label{thm:SM}
For even $n\ge2$, $H^k(\SM(n))=0$ for $1\le k\le n$. For odd $n\ge3$ the basis through degree $n$ is $1,\alpha,\beta,\alpha\beta$, where
\[
 \deg\alpha=(n-1)/2,\qquad \deg\beta=(n+1)/2,\qquad
 q(\alpha)=q(\beta)=-1,\qquad \alpha^2=0.
\]
Also $\beta^2\ne0$ in degree $n+1$.
\end{theorem}

\begin{proof}
We give the calculation for $L(s)$. In columns $i>0$ the lower rows vanish for every tensor with a free factor. At $s=2b-n$, put $d=n-b$. The split factors from $K_{b+1},K_b$ give two generators in positions $(1,d-1),(1,d)$, the latter only if $d<n$. Indeed Lemma~\ref{lem:shift} and traceless invariance require $j=\sum p_s$ as before. In the first generator the $d-1$ translations and the constant $(b+1)$-vector have $g=-n$, $w_2=b-d=s$. In the second one uses $d$ translations and the section of a constant $b$-vector, with the same weights. Thus both are invariant under $nT+sH$. Their parities are $b+2$ and $b$ modulo two. Products with $j<n$ are nonzero subject to the square signs $(-1)^n,(-1)^{n+1}$, by the disjoint-set evaluation of Theorem~\ref{thm:SB} in the split coordinates.

At $s=n$ the sole nonfree factor is dual to $T\theta_n$, giving a generator at $(1,0)$ of parity $n$ and $q=-1$. In every case the lower rows in column $i$ have $q=-i$. Hence no differential connects them. The row $j=n$ in positive columns starts in total degree $n+1$ and can only hit degrees $\ge n+2$. At $s=-n$ there is also a volume form at $(0,n)$, since $nT+sH$ acts trivially on $A$. It is a permanent cycle from the first direct summand in Lemma~\ref{lem:ss} and cancels the extra target factor. Thus all the indicated lower-row products through degree $n+1$ survive. The products of lifts have these leading terms. Setting $s=1$ gives the assertion, including $\beta^2$ at $(2,n-1)$. Lemma~\ref{lem:inv} now proves the nonnegative-sector absolute assertion for $\SM$ through degree $2n$.
\end{proof}

\begin{corollary}\label{cor:deform}
For $n\ge2$ the parameters of $\mathfrak b_\lambda(n)$ with positive-degree cohomology through $n$ are exactly $\infty$ and $1/d$ for $1\le d\le n$. At $1/d$ take ordered monomials in the generators of degrees $d,d+1$ above, omitting the latter for $d=n$. At $\infty$ take powers of the degree-one generator. Discard degrees above $n$ and repetitions with negative square sign. The square signs are $(-1)^n,(-1)^{n+1}$ at $1/d$ and $(-1)^{n+1}$ at $\infty$. The remaining monomials form a basis.
\end{corollary}
\begin{proof}
In this range all positive columns are accounted for in the lower rows. For $s\ne n$, $n+s=2b$ is equivalent to $\lambda=1/(n-b)$. The products there give a basis of the associated graded and hence their lifts give a basis. For $\lambda=0$ use Theorem~\ref{thm:stability} for $\B$.
\end{proof}

\subsection{Recovering the relative rings}\label{sec:recover}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:stability}]
For $L=\B,\M,\SB,\SM$ take the sectors of the theorem and put $D=C^*(L,\kk)$ there. Let $P$ be the polynomial ring in the indicated formal Chern generators. For each generator $c$ introduce an exterior symbol $h$ of degree $\deg c-1$, with $dh=c$. We have maps
\[
 P\otimes\Lambda(h)\longrightarrow D\otimes\Lambda(h)
 \longrightarrow C^*(L),
\]
where the first evaluates the curvature polynomials and the second uses the absolute transgression forms of Section~\ref{sec:structure}. All maps preserve the chosen sectors. Filtering by horizontal degree, the second map is an isomorphism on $E_2$ by~\eqref{eq:HS}, since the primitives restrict to exterior generators on $\kk$. Thus it is a quasi-isomorphism.

The first complex is the Koszul resolution of $\C$, and the second has the same cohomology through $2n$ by the absolute calculation. The mapping cone of the first arrow is therefore acyclic through $2n$ (the source also vanishes in cohomology in degree $2n+1$). Filter this cone by at most a given number of exterior symbols. Its first page is the cohomology of the cone of $P\to D$ tensored with $\Lambda(h)$. A lowest-degree nonzero class of the base cone, placed in exterior length zero, must survive. No differential leaves it, and any source hitting it would require lower base degree. Hence the base cone vanishes in cohomology through $2n$, proving the claimed isomorphism.

For $\Le,\SLie$ use the relative insertion sequence. Its insertion maps vanish on cohomology in range by evenness of the polynomial degrees. The connecting homomorphism sends a lifted Chern polynomial to its product with $\omega$, by differentiating $u$ times its representative. This identifies the kernel and quotient in every degree and proves the ring descriptions.
\end{proof}

\section{Invariant graphs at finite rank}\label{sec:graphs}

We use the external $\gl(n)$ action in grade zero, imposing also $w_2=0$ for the contact families. In these sectors invariance under the chosen $\kk$ is equivalent to external invariance. For $\SB,\SLie$ this uses the vanishing action of the external scalar on $g=0$.

\subsection{Simple directed graph realization}

Fix $k \ge 0$ and edge count $M \ge 0$ (where $M = k + p$ for $\B, \Le, \SB, \SLie$ at $w_2 = 2p$, and $M = k - C \le k$ for $\M, \SM$). A \emph{labeled simple directed graph} on $k$ vertices $\{0, \dots, k-1\}$ consists of binary vertex labels $c = (c_0, \dots, c_{k-1}) \in \{0,1\}^k$ (all $0$ for $\B, \Le, \SB, \SLie$) and an edge set $E \subseteq \{0,\dots,k-1\}^2$ of size $|E| = M$ (allowing at most one self-loop $(r,r)$ per vertex and no parallel edges). Denote by $a_r = |\{u : (u,r) \in E\}|$ and $b_r = |\{s : (r,s) \in E\}|$ the in-degree and out-degree of vertex $r$, and set $p_r = (b_r + c_r + 1) \bmod 2$.

For an ambient algebra $\ggo=\B,\Le,\M$ assign the chain
\begin{equation}\label{eq:Phi-n}
 \Phi_n(c, E) = \sum_{\substack{i_e \in \{1,\dots,n\} \\ \forall e \in E}} v_0 \wedge v_1 \wedge \cdots \wedge v_{k-1} \in C_k(\ggo(n))^{\gl(n)},
\end{equation}
where each vertex carries the generating function
\[
 v_r = T^{c_r}\Biggl(\prod_{(u,r)\in E} x_{i_{(u,r)}}\Biggr)\Biggl(\prod_{\substack{(r,s)\in E \\ \text{increasing } s}} X_{i_{(r,s)}}\Biggr).
\]
Relabeling vertices by $\sigma \in S_k$ multiplies $\Phi_n(c, E)$ by the product of the super-exterior permutation sign of $(v_0, \dots, v_{k-1})$ and the Grassmann inversion signs from re-sorting each vertex's outgoing target list. Graphs admitting an odd automorphism vanish identically. Let $\mathcal{G}_{k,M}(\ggo)$ be the finite-dimensional $\C$-vector space spanned by $S_k$-orbits of simple directed graphs with no odd automorphism, choosing one signed representative per orbit. For $\Le$ exclude isolated vertices. For relative chains also exclude $(c_r,a_r,b_r)=(0,1,1)$ and, for $\M$, $(1,0,0)$.

\begin{theorem}[Invariant graph complexes]\label{thm:graph-bicomplex}
Use the ambient family $\ggo=\B,\Le$ or $\M$, respectively, for the special family $\ggo_{\rm sp}=\SB,\SLie$ or $\SM$. Work in $g=0$ and, for the contact case, $w_2=0$. The following statements hold for absolute and relative chains.
\begin{enumerate}
\item Evaluation $\Phi_n$ on ambient graphs spans the invariant chains for every $n$. It is an isomorphism in edge count $M$ for $n\ge M$.
\item On the ambient graph spaces the boundary is $\dd(n)=\dd_0+n\dd_1$, with
\[
 \Phi_n\dd(n)=\dd_{\rm CE}\Phi_n,\qquad
 \dd_0^2=\dd_1^2=\dd_0\dd_1+\dd_1\dd_0=0.
\]
\item Mark vertex zero and take signed orbits only under permutations of the other vertices. At the mark allow the full polynomial target of divergence, including constants, even for $\SLie$. The other vertices retain the ambient exclusions. Use subscripts $k,M,C$ to record vertices, edges and $T$ labels, omitting $C$ in the Buttin case. The marked divergence $\widehat D(n)=\widehat D_0+n\widehat D_1$ has source and target
\[
\begin{array}{ll}
 \SB,\SLie\colon &\mathcal G_{k,M}\longrightarrow\mathcal G^{\rm mk}_{k,M-1},\\[3pt]
 \SM\colon &\displaystyle\bigoplus_{M+C=k}\mathcal G_{k,M,C}
 \longrightarrow\displaystyle\bigoplus_{M'+C'=k-1}\mathcal G^{\rm mk}_{k,M',C'} .
\end{array}
\]
Negative counts give zero spaces. For $k\ge1$ the invariant special chains identify with $\ker\widehat D(n)$ whenever $n\ge M$ in the first case or $n\ge k$ in the second.
\end{enumerate}
\end{theorem}

\begin{proof}
The first fundamental theorem for $\gl(n)$ spans balanced invariant tensors by pairings of $V$ and $V^*$. Passing to the symmetric, alternating and super-exterior quotients preserves this spanning property by complete reducibility. Parallel edges vanish because the sum of $(X_iX_j)_r\otimes(x_ix_j)_s$ over $i,j$ is zero, also when $r=s$. For independence when $n\ge M$, assign distinct indices to all edges of one graph. The resulting monomial word recovers its graph up to relabeling, since each index occurs at one source and one target. All contributions to this word have the same sign precisely when the stabilizer acts with positive sign. Thus every surviving orbit has a nonzero coefficient on a word unique to it.

For the boundary, move the second member of a bracket pair next to the first with the super-exterior sign and use the Chevalley--Eilenberg sign. Equivalently, for zero-based positions $i<j$ replace $v_i$ by $[v_i,v_j]$ and omit $v_j$ with sign
$(-1)^{j+|v_j|\sum_{i<r<j}|v_r|}$.
Use left derivatives and reorder the remaining outgoing lists. A contact term removes a $T$ label and preserves $M$. A Buttin term pairs an incoming edge $(u,i)$ with an outgoing edge $(j,s)$, or interchanges $i,j$. Distinct edges splice to $(u,s)$, after remapping endpoints to the merged vertex. If the two chosen edges coincide, their common index is unconstrained and summation contributes $n$. Both operations decrease $M$ by one. Project out forbidden vertices in the quotient. This proves the intertwining identity for every $n$. Injectivity in sufficiently large ranks implies that each coefficient of the quadratic polynomial $\dd(n)^2$ vanishes.

For a homogeneous map $L:U\to W$, move one input to the front with its super-exterior sign, apply $L$ there, and sum over inputs. The resulting map to $W\otimes\Lambda_s^{k-1}U$ has kernel $\Lambda_s^k(\ker L)$. Indeed, split off a complement to $\ker L$, invert $L$ on its image there and wedge the marked factor back in. On the summand with $j$ complementary factors this composite acts by $j$. For relative chains take $U$ to be the complement of the ambient $\kk$ obtained by deleting the entire even degree-zero block. Its intersection with the special algebra complements the special $\kk$, since the constraint is homogeneous in degree and parity. In $\Le$, $\Delta$ is well defined on representatives modulo constants, with values in the full function space.

Apply this construction to $\Delta$ or $(1-E)\dd_T-\Delta$. Splicing two distinct edges at the mark and deleting a loop give the same degree changes and trace factor as above. The $T$ derivative alone changes $(M,C)$ to $(M,C-1)$. The distinct-index argument works with the mark fixed, proving the kernel description. In the absolute complex, taking separate kernels for each contact edge count would lose $h_n$, whose two summands cancel under divergence. In smaller ranks one takes the kernel after evaluating the marked output and then factors out the kernel of source evaluation.
\end{proof}

In particular $M\le k^2$ for a graph on $k$ vertices. At $g=0$ in the Buttin families only $-k\le w_2/2\le k^2-k$ can contribute. Below the injectivity threshold the graph relations must be imposed before reading off Betti numbers. If $K_j=\ker\Phi_n$ in chain degree $j$ and $B_j$ is the span of the specialized incoming graph boundaries, then for ambient families the chain dimension is $\dim\mathcal G_j-\dim K_j$ and the incoming rank is $\dim(K_j+B_j)-\dim K_j$. Graphs of outdegree above $n$ may be discarded, since they and their concrete boundaries vanish.

\section{Chern subalgebras and finite-rank computations}
\label{sec:non-truncation}

For ordinary formal vector fields $\W(n)$ the relative Chern ring is truncated above cohomological degree $2n$~\cite{Fuks}. For volume-preserving fields one must distinguish the Chern subring from all relative cohomology. For example, $\SV(2)$ is the algebra of formal Hamiltonian fields in the plane, with a relative symplectic class and the weight-eight Gel'fand--Kalinin--Fuks class~\cite{KM}. Here odd arguments allow repeated inputs, and restriction to small pairs detects classes in arbitrarily high degrees.

\begin{theorem}[Detection of Chern classes]\label{thm:embeddings}
Let $n\ge2$ and use the relative pairs and matrix identifications of Section~\ref{sec:structure}.
\begin{enumerate}
\item In $\B(n)$ and $\Le(n)$ there is a subsuperalgebra $\mathfrak a_n\cong\sll(n|1)$ with even part $\gl(n)$ and odd part spanned by the $x_a$ and $u_b=HX_b$. On this pair the total Chern polynomial restricts to $(1-t\lambda)^{n-1}$, where $\lambda$ generates the relative polynomial ring in degree two.
\item The classes $c_2,c_4,\ldots,c_{2\lfloor n/2\rfloor}$ generate a polynomial subalgebra for all six pairs.
\item All powers of $c_1$ are nonzero for $\B,\Le,\M,\SM$.
\end{enumerate}
\end{theorem}

\begin{proof}
For the first assertion the pure brackets of the $x_a$ vanish. The mixed bracket is
\[
 \{x_a,u_b\}_{Bb}=x_aX_b-\delta_{ab}H.
\]
Also $\dd_{x_i}u_a=X_iX_a$ and $\dd_{X_i}u_b=x_iX_b-\delta_{ib}H$. In the bracket of $u_a,u_b$ the two terms containing $x_i$ sum to $HX_aX_b$ apiece, and the two Kronecker terms sum to $-2HX_aX_b$. Thus the odd brackets agree with those of the row and column units of $\sll(n|1)$ under
\[
 E_{n+1,a}\mapsto x_a,\quad E_{b,n+1}\mapsto u_b,\quad
 \operatorname{diag}(A,\tr A)\mapsto A-(\tr A)I
\]
in the matrix coordinates $x_aX_b=E_{ba}$. The even map is invertible since $1-n\ne0$. It respects brackets and gives exactly the dual and standard actions on these odd spaces, since $H$ is invariant. This proves the embedding, also before quotienting by constants.

The odd quotient has zero relative differential. Its invariant polynomial ring is generated by $\lambda=\sum_a x_a^*u_a^*$ by the first fundamental theorem. The curvature is the outer product $(u_b^*x_a^*)_{ba}$ minus $\lambda I$. The rank-one determinant formula gives
\[
 \det(I+tR)=(1-t\lambda)^{n-1},\qquad
 c_j|_{\mathfrak a_n}=(-1)^j\binom{n-1}{j}\lambda^j .
\]
In particular $c_1$ detects a polynomial ring.

For the second assertion take the quadratic functions. Their even part is $\gl(n)$ and their odd part is $\Pi(S^2V^*\oplus\Lambda^2V)$. Write $S$ and $A$ for the symmetric and skew matrices of the two quadratics, normalized with a factor $1/2$ in the quadratic forms. The mixed bracket has matrix $\pm AS$ by differentiation, hence trace zero. The same-type odd brackets are zero. This realizes the periplectic pair $(\pe(n),\gl(n))$ in $\B,\Le$, and the traceless pair $(\spe(n),\sll(n))$ in $\SB,\SLie$. The map $f\mapsto-f$ on $T$-free functions intertwines the Buttin and contact brackets. It gives the first pair in $\M$ and the traceless pair in $\SM$, with the same matrix coordinates on the traceless part.

Again the relative differential is zero. In the periplectic pair the relative cochains are the $\mathrm{GL}(n)$-invariant polynomials in $S,A$. In the traceless pair they are $\mathrm{SL}(n)$-invariants, and taking $g=0$ restores precisely the $\mathrm{GL}(n)$-invariants. For example $\det S$ is an additional invariant outside grade zero. In the balanced ring polarization and complete contractions give products of traces of alternating words in $A,S$, since each matrix has two indices of the same variance. Odd traces vanish by transposing and using cyclicity. Equivalently,
\[
 \det(I+tAS)=\det(I-tSA)=\det(I-tAS).
\]
Newton's identities and Cayley--Hamilton thus give generation by the even coefficients. Setting $S=I$ and taking independent skew blocks
$\left(\begin{smallmatrix}0&a_j\\-a_j&0\end{smallmatrix}\right)$
with one additional zero if necessary gives $\prod_j(1+t^2a_j^2)$. Its coefficients are algebraically independent. Restriction proves the assertion in each ambient pair.

The $T$-free embedding also detects $c_1$ in $\M$. For $\SM$ use instead the span of $\kk$ and the odd elements $x_a,TX_b$. Both odd spaces are $\kk$-stable and contained in the divergence kernel. The pure brackets vanish and
\[
 \{x_a,TX_b\}_{Mb}=x_aX_b+\delta_{ab}T
\]
corresponds to $-E_{ba}$. Thus the relative differential on this smaller pair is zero and the curvature is a negative outer product. Its trace is a nonzero polynomial, while all higher Chern classes restrict to zero. This proves the last assertion.
\end{proof}

\subsection{Restriction to odd vector fields and translations}

The functions linear in $x$ realize the vector fields $W(0|n)$ on the purely odd space by $\sum x_i g_i\mapsto\sum g_i\dd_{X_i}$. Our next test uses the odd directions $\dd_{X_1},X_1X_a\dd_{X_a}$ of the detecting subalgebra in Bagci--Kujawa--Nakano~\cite{BaKN}, who compute the relative ring for $W(0|n)$. Compare also Bagci~\cite{Bagci} for the divergence-free algebra enlarged by the Euler field, and Boe--Kujawa--Nakano~\cite{BKN} for classical pairs including the periplectic case. We give the restrictions explicitly since we need the individual Chern classes and the extension cocycle.

\begin{theorem}\label{thm:detect}
For $n\ge2$ the indicated polynomial subalgebras embed in relative cohomology.
\[
 \begin{array}{ll}
 \C[c_1,\ldots,c_{n-1}] & \B,\Le,\M,\\
 \C[c_2,\ldots,c_{n-1}] & \SB,\SLie,\SM .
 \end{array}
\]
For $\Le,\SLie$ the embeddings extend after tensoring with $\Lambda(\omega)$. For each of the $\Le$ and $\B$ pairs, the kernel $I_n$ on $\C[c_1,\ldots,c_n]$ satisfies
\[
 I_n\subseteq c_n\,(c_j:1\le j\le n,\ j\text{ odd}).
\]
\end{theorem}
\begin{proof}
For independent parameters $t_2,\ldots,t_n$ put
\[
 Q=x_1+\sum_{a=2}^n t_a x_aX_1X_a,\qquad
 h=\tfrac12[Q,Q]=\sum_{a=2}^n t_a x_aX_a,\qquad
 \Delta Q=-\Big(\sum_{a=2}^n t_a\Big)X_1 .
\]
Indeed the quadratic terms in the parameters contain $X_1^2$. Jacobi gives $[h,Q]=0$. Use the pair spanned by $Q,h$ relative to $\C h$, imposing $\sum t_a=0$ in the special cases. Use the negative of these functions in the contact algebras. The relative differential is zero. With $z$ dual to $Q$, the determinant restricts to
\[
 \prod_{a=2}^n(1+t\,t_a z^2).
\]
The elementary symmetric functions in the parameters are independent, with just the first set to zero on the trace hyperplane. This proves the embeddings. In the quotients by constants adjoin $X_1$ to the test pair. It commutes with $h,Q$ there, and $\omega$ restricts to $X_1^*z$ up to sign. This proves the tensor assertion and forces every Chern relation to be divisible by $c_n$.

For even $n$, restriction to the periplectic pair kills precisely the ideal of odd-indexed generators and detects $c_n$ by Theorem~\ref{thm:embeddings}. For odd $n$ restrict on disjoint coordinates to the rank-one pair and the periplectic pair of rank $n-1$. The first factor can be taken to be $\Le(1)$ or $\B(1)$ respectively. Their images commute with the quadratics on the remaining variables. The total polynomial becomes
\[
 (1+ut)(1+v_2t^2+\cdots+v_{n-1}t^{n-1}),
\]
where $u=c_1$ in rank one is nonzero by Theorem~\ref{thm:stability} and $u^2=0$ since both copies would require the even input $X_1$. The $v_{2j}$ are independent. If $c_n f$ vanishes, its image $u v_{n-1} f(0,v_2,0,v_4,\ldots,0)$ vanishes. By the tensor product formula, setting the odd-indexed variables to zero must annihilate $f$. This proves the containment also in odd rank.
\end{proof}

We illustrate the Chern relations of Theorem~\ref{thm:kernel} with the first two even degrees beyond the stable range in rank three and the first in rank four.

\begin{proposition}[Ranks three and four beyond the stable range]\label{prop:three}
For $(\Le(3),\gl(3))$ we obtain the following bases over $\C$.
\[
\begin{array}{c|ll}
 k & (g,w_2)=(0,0)&(g,w_2)=(0,-2)\\ \hline
 8& c_1^4,\ c_1^2c_2,\ c_2^2 & \omega c_1^3,\ \omega c_1c_2\\
 10& c_1^5,\ c_1^3c_2,\ c_1c_2^2,\ c_2c_3 &
 \omega c_1^4,\ \omega c_1^2c_2,\ \omega c_2^2
\end{array}
\]
In particular $c_1c_3=\omega c_3=0$. For $(\Le(4),\gl(4))$ a basis of $H^{10}_{0,-2}$ is
\[
 \omega c_1^4,\quad\omega c_1^2 c_2,\quad \omega c_2^2,\quad \omega c_1 c_3,
 \qquad\text{and}\qquad \omega c_4=0 .
\]
The relations $\omega c_n=0$ also hold for the special pairs at $n=3,4$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:kernel} the weight-zero relative ring of $\Le(3)$ is
\[
 \C[c_1,c_2,c_3]/(c_1c_3,c_3^2).
\]
Its monomial bases in degrees eight and ten give the first column of classes. In weight $-2$ the same theorem gives $\omega\,\C[c_1,\ldots,c_{n-1}]$ for $\Le(n)$, with $\deg\omega=2$ and $\deg c_j=2j$. Taking the indicated degrees at $n=3,4$ gives the remaining bases. The relation $\omega c_n=0$ holds for both $\Le(n)$ and $\SLie(n)$ by the theorem.
\end{proof}

\subsection{Localization at the odd translations}\label{sec:localization}

To determine the Chern relations in every rank we invert the coordinates dual to the odd translations $x_i$ and compare with local cohomology along their common zero locus.

\begin{theorem}[Chern relations]\label{thm:kernel}
Let $n\ge2$. Put $R=\C[c_1,\ldots,c_n]$ for $\B,\Le$ and $R=\C[c_2,\ldots,c_n]$ for $\SB,\SLie$. Let $J_n\subset R$ be the ideal generated by the products $c_nc_j$ with $c_j\in R$ and $j$ odd.
\begin{enumerate}
\item For each of the four pairs the kernel of $R\to H^*(L,\kk)$ is $J_n$.
\item For $\Le$, and for $\SLie$ in grade $g=0$, the relative cohomology in weights $w_2\le0$ is
\[
 R/J_n\quad(w_2=0),\qquad \omega\,R\cong R/(c_n)\quad(w_2=-2),\qquad 0\quad(w_2<-2).
\]
In particular $\omega c_n=0$, and every class with $(g,w_2)=(0,0)$ is a polynomial in the Chern classes.
\end{enumerate}
\end{theorem}

For example, the ring of $\SLie(3)$ in bidegree $(0,0)$ is $\C[c_2,c_3]/(c_3^2)$. In rank one the same relations $c_1^2=\omega c_1=0$ hold by Proposition~\ref{prop:one}.

For the proof take $\kk=\gl(n)$ in all four cases, replacing the special algebras by $\SB(n)\oplus\C H\subset\B(n)$ and $\SLie(n)\oplus\C H\subset\Le(n)$. The quotient by the reductive subalgebra is unchanged, and invariance under $H$ selects $g=0$. Thus the new relative complex is the $g=0$ part of the old one. Here $c_1=0$, since brackets of divergence-free functions are divergence-free.

Let $C=C^*(L)$ be the absolute complex. Multiplying each product $ab$ by $(-1)^{|a|\deg b}$ makes it a free supercommutative algebra for the total parity $\deg+|\cdot|$, with $d$ an odd derivation. Let $\xi_i,\theta_i$ be dual to $x_i,X_i$ and let $\mu_{ij}$ be dual to $x_iX_j$. Let $S$ and $A$ be the symmetric and skew matrices of coordinates on the quadratic functions in $x$ and in $X$. The entries of $\xi,S,A$ are even and those of $\theta,\mu$ are odd. With suitable normalizations
\begin{equation}\label{eq:structure}
 d\xi=\mu\xi+S\theta,\qquad d\theta=-\mu^{T}\theta+A\xi,\qquad \omega=\xi^{T}\theta .
\end{equation}
No other brackets have a component in standard degree $-1$ or a constant term. The generators of $C$ other than $\xi_i,\theta_i$ have $w_2\ge0$, except that for $\B$ and $\SB\oplus\C H$ there is one further even generator $u$ of weight $-2$, dual to the constant $1$, with $du=\omega$.

Put $P=\C[\xi_1,\ldots,\xi_n]$. Let $V$ be the affine variety of pairs $(\xi,\eta)$ with $\xi^T\eta=1$. Projection to $\xi$ makes it a bundle of affine spaces of dimension $n-1$ over $\C^n\setminus0$. Correspondingly adjoin to $C$ even variables $\eta_i$ and odd variables $\zeta_i=d\eta_i$, and put
\[
 \widetilde C=C[\eta,\zeta]\big/\big(\xi^T\eta-1,\ \xi^T\zeta+(d\xi)^T\eta\big).
\]
Give $\eta$ degree $-1$ and weights $(g,w_2)=(-1,1)$, and $\zeta$ degree zero and the same weights. Extend the action by the representation dual to $\xi$ on $\eta$, with $\iota_h\eta=0$ and $\iota_h\zeta=\mathcal L_h\eta$. A subscript $\kk$ will denote the invariant horizontal part, so $C_\kk=C^*(L,\kk)$.

\begin{lemma}\label{lem:localize}
Let $n\ge2$. Let $H^n_{(\xi)}(P)$ be the top local cohomology of $P$, with basis the monomials $\xi^{-\alpha}$ with all $\alpha_i\ge1$, and put $Q=C\otimes_PH^n_{(\xi)}(P)$. Then $Q_\kk$ carries a differential making it a differential graded $C_\kk$-module, and there is a long exact sequence of $H^*(C_\kk)$-modules, up to signs,
\[
 \cdots\to H^{m-n}(Q_\kk)\to H^m(C_\kk)\to H^m(\widetilde C_\kk)\to H^{m-n+1}(Q_\kk)\to\cdots .
\]
The sequence is natural for maps of the cochain algebras preserving $\xi$ and the Cartan operations.

More generally, let $G$ be a reductive algebraic group with Lie algebra $\mathfrak g$ and a representation $\sigma\colon G\to\mathrm{GL}(n)$, possibly with kernel. Let $E$ be a supercommutative algebra with an odd differential, a rational action of $G$ and contractions $\iota_h$ for $h\in\mathfrak g$ satisfying the Cartan relations. Suppose that $E$ has an integer grading which $d$ raises by one, that $G$ preserves this grading and contractions lower it by one, that it contains even horizontal elements $\xi_i$ of degree one on which $G$ acts by $\sigma$, that $E$ is freely generated over its horizontal part $E_{\rm hor}$ by the components of an equivariant $\mathfrak g$-valued connection $\mu$ of degree one, and that $E_{\rm hor}$ is free over $P$. Define $\widetilde E$ and $Q_E=E\otimes_PH^n_{(\xi)}(P)$ as above. Then the same statements hold for the $G$-basic parts, with degrees taken in the given grading. The sequence is natural for maps $E\to E'$ which preserve $\xi$ and the grading and commute with the action and contractions of a reductive subgroup $G'\subseteq G$, where $E'$ satisfies the hypotheses for $G'$.
\end{lemma}
\begin{proof}
We write the proof for $C$ and $\mathrm{GL}(n)$. In the general case use the matrix of the infinitesimal representation applied to $\mu$ in the two covariant derivatives below. The full $\mathfrak g$-valued connection still supplies the generators removed by horizontality. Write $\nabla\xi=d\xi-\mu\xi$, which is $S\theta$ here, and $\nabla\eta=\zeta+\mu^T\eta$. Both are horizontal by the Cartan relations. The change of variables
\[
 \rho=\nabla\eta+((\nabla\xi)^T\eta)\eta
\]
is an invertible translation of the odd generators over $C[\eta]$. Its entries are horizontal and the second relation becomes $\xi^T\rho=0$. Thus as graded algebras the horizontal part of $\widetilde C$ is $C_{\rm hor}\otimes_P\Omega_{V/\C^n}$, with $\rho_i$ corresponding to $d_{\rm rel}\eta_i$. On basic elements filter by cohomological degree minus the number of $\rho$'s. This filtration is finite in every degree since there are at most $n-1$ such factors. In $d\eta$ the term of $\rho$-degree one is $\rho$, and $d\rho$ contains at most one $\rho$ since $\rho-\zeta$ involves only $C$ and $\eta$. Thus the leading differential is $d_{\rm rel}$.

Over $U=\C^n\setminus0$ the projection $p\colon V\to U$ is affine. On each $D(\xi_i)$ one eliminates $\eta_i$, so the polynomial Poincar\'e lemma gives a quasi-isomorphism $\mathcal O_U\to p_*\Omega^\bullet_{V/U}$. The terms on the right are acyclic for global sections since $p$ and $V$ are affine. Hence the cohomology of global relative forms is $H^*(U,\mathcal O_U)$. The \v{C}ech complex on these opens gives $P$ in degree zero and $H^n_{(\xi)}(P)$ in degree $n-1$, with no other terms. The algebra $C_{\rm hor}$ is free over $P$, and taking $\mathrm{GL}(n)$-invariants is exact on these locally finite algebraic modules. The first page for $\widetilde C_\kk/C_\kk$ is therefore $Q_\kk$, in the single row with $n-1$ relative differentials. Here $\xi^{-\alpha}$ has internal degree $-|\alpha|$ and total cohomological degree $n-1-|\alpha|$ on that row. Only $d_1$ can remain. The quotient thus has cohomology $H^{*-(n-1)}(Q_\kk)$, and its connecting map supplies the remaining shift. Multiplication by $C_\kk$ preserves relative form degree. The construction is functorial since the maps extend by fixing $\eta,\zeta$ and preserve the filtration.
\end{proof}

\begin{lemma}\label{lem:complement}
Let $n\ge2$. The map $R\otimes\Lambda(\omega)\to H^*(\widetilde C_\kk)$ is onto. Its kernel is the ideal $(c_n)$ for $\Le,\SLie$ and $(c_n,\omega)$ for $\B,\SB$.
\end{lemma}
\begin{proof}
First take the quotients by constants. Let $e$ be the first coordinate vector and let $\mathfrak l=\gl(n-1)$ act on the other coordinates. The group $\mathrm{GL}(n)$ is transitive on $V$ with stabilizer $\mathrm{GL}(n-1)$ at $(e,e)$, so invariants are determined by their restriction to this fibre. Evaluation at $\xi=\eta=e$, $d\xi=\zeta=0$ identifies $\widetilde C_\kk$ with the $\mathfrak l$-invariant $\mathfrak l$-horizontal part of $C^1=C/(\xi-e,\,d\xi)$. Here the relation $d\xi=0$ expresses the first column of $\mu$ through $S\theta$, and the independent $\rho_j$ for $j\ge2$ restrict to $\mu_{1j}$. Thus the fibre map is an isomorphism on horizontal generators. Conversely a stabilizer-invariant polynomial on this fibre extends by translation, regularly by local choices of a basis of $\ker\eta^T$ completing $\xi$. The remaining horizontal generators are the $\theta_i$, the $\mu_{1j}$ with $j\ge2$, and the generators with $w_2\ge0$ outside $\gl(n)$.

Filter the $\mathfrak l$-basic part of $C^1$ by polynomial degree at least $p$ in these generators. The integer $\deg+w_2$ vanishes on $\xi_1$ and so descends to $C^1$. It is zero on the $\theta_i$ and positive on the other generators. Since the $\theta_i$ are odd, the filtration is finite for each value of this integer. The linear part of the differential is dual to $\operatorname{ad}x_1=\dd_{X_1}$ on $L/Z$, where $Z$ is the span of $\mathfrak l$ and all $x_i,x_iX_1$. This $Z$ is a subcomplex with cohomology $\mathfrak l$.

On $\Le(n)$ the cohomology of $\dd_{X_1}$ is spanned by $X_1$. For the special case let $K=\ker\Delta$ on all functions and put $\Delta'=\sum_{i\ge2}\dd_{x_i}\dd_{X_i}$. A cycle in $K$ is a function $f$ independent of $X_1$ with $\Delta'f=0$. It is a boundary if and only if $\Delta(X_1f+h)=\dd_{x_1}f+\Delta'h=0$ has a solution $h$ independent of $X_1$. By the Poincar\'e lemma the cohomology of $\Delta'$ is $\C[x_1]X_2\cdots X_n$. Writing $[f]=p(x_1)X_2\cdots X_n$ in this cohomology, the obstruction to solving for $h$ is $p'(x_1)X_2\cdots X_n$. Thus the classes in $K$ have basis $x_1^kX_2\cdots X_n$ with $k\ge1$, working degree by degree. Dividing by constants adds $X_1$ since $\dd_{X_1}X_1=1$. The enlargement by $H$ splits as a complex using $x_2X_2$, a cycle with $\Delta(x_2X_2)=1$.

The map from $\mathfrak l$ to the cohomology of $L$ vanishes for $\Le$. In the special case it is the trace times the class of $x_2X_2$. Indeed $y_m=X_1m$ satisfies $\dd_{X_1}y_m=m$ and $\Delta y_m=-X_1\tr m$ for $m\in\mathfrak l$. Put $\mathfrak l'=\mathfrak l$ or $[\mathfrak l,\mathfrak l]$, respectively. The cohomology of $L/Z$ is then spanned by $X_1$, by elements $y_m$ with $\dd_{X_1}y_m=m$ for $m\in\mathfrak l'$, and in the special case by the $x_1^kX_2\cdots X_n$ with $k\ge1$. The scalar matrix in $\mathfrak l$ acts on the last classes by $n-1$ and trivially on the others, so they do not contribute to invariants. Since the $y_m$ are odd, the first page is
\[
 \Lambda(\theta_1)\otimes S(\mathfrak l'^*)^{\mathrm{GL}(n-1)} .
\]
The form $\omega$ restricts to $\theta_1$. On $C^1$ compare the full matrix connection with its lower $(n-1)$-square block extended by zeros. Both reproduce $\mathfrak l$ on contraction and are equivariant, so the usual transgression along their affine segment is $\mathfrak l$-basic. The block curvature has zero top determinant in size $n$. Its linear part on $y_m$ is $[x_1,y_m]=m$ up to sign, so its lower Chern forms have leading terms the characteristic coefficients on $\mathfrak l'$. These generate the invariant ring, with the first omitted in the traceless case. All generators are thus permanent cycles and the assertion follows.

For $\B$ and $\SB\oplus\C H$ the complex is the preceding one with the polynomial variable $u$ adjoined. Filter by degree at most $N$ in $u$. The first page is the preceding answer tensored with $\C[u]$, and $d(u^N)=Nu^{N-1}\omega$ leaves $R/(c_n)$. Equivalently, adjoining $u$ to the quasi-isomorphism given by the lower Chern forms and $\omega$ preserves it, first by induction on $N$ and then by exactness of filtered unions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kernel}]
By Lemma~\ref{lem:complement} the sequence of Lemma~\ref{lem:localize} splits into short exact sequences
\begin{equation}\label{eq:short}
 0\to H^{m-n}(Q_\kk)\to H^m(C_\kk)\to H^m(\widetilde C_\kk)\to0 .
\end{equation}
First take $\Le$ and $\SLie$. In $Q_\kk$ a monomial $\xi^{-\alpha}$ has $w_2=|\alpha|\ge n$, each $\theta_i$ has $w_2=-1$, and the other generators have $w_2\ge0$. Thus $Q_\kk$ vanishes for $w_2<0$, while for $w_2=0$ it is
\[
 (\C[S,A]\,\tau)^{\mathrm{GL}(n)},\qquad
 \tau=\theta_1\cdots\theta_n\,\xi_1^{-1}\cdots\xi_n^{-1}.
\]
Put $\varepsilon=\det(S)\,\tau$. We claim that this space is $\C[S,A]^{\mathrm{GL}(n)}\varepsilon$. Both $\theta_1\cdots\theta_n$ and the socle $\xi_1^{-1}\cdots\xi_n^{-1}$ transform by $\det^{-1}$, as is seen on the diagonal torus. Thus $\tau$ transforms by $\det^{-2}$ and $\varepsilon$ is invariant. If $f\tau$ is invariant, then $f$ is determined on nondegenerate $S=hh^T$ by the $\mathrm O(n)$-invariant polynomial $f(I,A)$. The first fundamental theorem writes the latter in traces of even powers of $A$. Therefore $f$ is $\det S$ times the same polynomial in traces of even powers of $SA$, as claimed. All elements of this space have the same total parity, so its differential is zero.

Since $\xi_i\tau=\theta_i\tau=0$, the class $c_j$ acts on this space by the coefficient of $t^j$ in $\det(I+tSA)$, up to sign. By the proof of Theorem~\ref{thm:embeddings} the odd coefficients vanish, and the even ones are independent and generate the invariants. Hence $\varepsilon$ generates $H^*(Q_\kk)_{w_2=0}$ over $R$, with annihilator $(c_j\in R:j\text{ odd})$.

In degree $2n$ the image of $H^n(Q_\kk)_{w_2=0}=\C\varepsilon$ is the kernel of $H^{2n}(C_\kk)_{w_2=0}\to R/(c_n)$. This kernel contains $c_n$, which is nonzero by Theorem~\ref{thm:stability}. So $\varepsilon$ maps to a nonzero multiple of $c_n$, and $H^*(Q_\kk)_{w_2=0}$ maps isomorphically onto $Rc_n$. With~\eqref{eq:short} this proves that $R$ maps onto the part $w_2=0$ with kernel $J_n$. For $w_2<0$ the last map in~\eqref{eq:short} is an isomorphism, and Lemma~\ref{lem:complement} gives the remaining assertions for $\Le,\SLie$.

For $\B$ and $\SB$, pullback from the quotients shows that $J_n$ is contained in the kernel. Conversely let $f\in R$ map to zero. By Lemma~\ref{lem:complement} we have $f=c_nf_1$. By naturality and~\eqref{eq:short}, $f_1\varepsilon$ is zero in $H^*(Q_\kk)$. Restrict cochains to the subalgebra $\langle1,x_i,X_i\rangle\oplus\pe(n)$ of elements with $w_2\le0$, contained in $L$ in both cases. There $dS=\mu S+S\mu^T$ and $d\mu=\mu^2-SA$. For the rest of the proof use the integer degree
\[
 r=\deg-(g+w_2)/2.
\]
The differential raises $r$ by one and the total parity is unchanged as a separate grading. Now $S$ has degree zero, $\xi,\mu$ have degree one and $\theta,A,u$ have degree two. The differential ideal generated by $S-I,dS$ is stable under $\mathrm O(n)$ and its contractions, since for $h\in\mathfrak{so}(n)$ the matrix $M=\iota_h\mu$ is skew and $\iota_h dS=MS+SM^T$ vanishes at $S=I$. Dividing by this ideal gives an algebra $D$ with $\mu^T=-\mu$ and
\[
 d\xi=\mu\xi+\theta,\qquad d\theta=\mu\theta+A\xi,\qquad d\mu=\mu^2-A,\qquad du=\xi^T\theta .
\]
With the degree $r$, both the restricted cochain algebra with $\mathrm{GL}(n)$ and the algebra $D$ with $\mathrm O(n)$ satisfy the hypotheses of the general form of Lemma~\ref{lem:localize}. In $D$ the connection is the skew matrix $\mu$, and the horizontal part $\C[\xi,A,u]\otimes\Lambda(\theta)$ is free over $P$. The map to $D$ preserves $\xi$ and $r$, commutes with the action and contractions of $\mathrm O(n)$, and extends by fixing $\eta,\zeta$. By naturality it induces a chain map from $Q_\kk$ to the corresponding complex $Q_D$ of $\mathrm O(n)$-basic elements. On the source basic complex $g=0$, so at fixed $w_2$ the degree $r$ differs from the cohomological degree by a constant. The sequence for the source in the degree $r$ is therefore the one used above.

The invariant element $u'=u-\frac12\xi^T\xi$ is closed since $\xi^T\mu\xi=0$. If $D_0$ is generated by $\xi,\theta,\mu,A$, then $D=D_0[u']$, so $H^*(Q_D)=H^*(Q_{D_0})\otimes\C[u']$. The differential of $D_0$ preserves the auxiliary degree counting $\xi,\theta$ with degree one and $\mu,A$ with degree zero. It extends to the relative model by assigning degree $-1$ to $\eta,\zeta$, so $d_1$ also preserves it. In auxiliary degree zero $Q_{D_0}$ consists of the elements $\phi(A)\tau$ with $\phi$ an $\mathrm O(n)$-invariant polynomial. These have the same parity, so nonzero ones represent nonzero classes. The image of $f_1\varepsilon$ is $\phi(A)\tau$, where $\phi$ is obtained by evaluating $f_1$ on the coefficients of $\det(I+tA)$, up to signs. The odd coefficients vanish and the even ones are independent. Since $\phi=0$, we get $f_1\in(c_j\in R:j\text{ odd})$ and $f\in J_n$.
\end{proof}

The theorem also gives the absolute cohomology of the two quotients in nonpositive standard degree.

\begin{corollary}\label{cor:absolute}
Let $n\ge2$ and let $L$ be $\Le(n)$, or $\SLie(n)$ in grade $g=0$. Let $O_n$ be the set of odd $j$ with $c_j\in R$, so $1\le j\le n$ for $\Le$ and $3\le j\le n$ for $\SLie$. Only even $w_2$ occur since $g=0$. Then $H^*(L)$ vanishes for $w_2<-2$, and its Poincar\'e series in the other two nonpositive weights are
\[
 t^2+t^{2n+1}\quad(w_2=-2),\qquad
 1+t^{2n}\Big(\prod_{j\in O_n}\big(1+t^{2j-1}\big)-1\Big)\quad(w_2=0).
\]
The classes with $w_2=-2$ are $\omega$ and the class of the cocycle in Proposition~\ref{prop:cartan-central}, which pairs with the Cartan cycle $Z_{2n+1}$. For $\Le(n)$ the first positive-degree class with $w_2=0$ has degree $2n+1$. It is represented by $\tau_1\smile c_n-b$, where $\tau_1$ is the absolute transgression form with $d\tau_1=c_1$ and $b$ is a relative cochain with $db=c_1c_n$. For $\SLie(n)$ the first positive degree in bidegree $(0,0)$ is $2n+5$ if $n\ge3$, and there is none if $n=2$.
\end{corollary}

For example the series at $w_2=0$ is $1+t^5$ for $\Le(2)$, $1+t^7+t^{11}+t^{12}$ for $\Le(3)$ and $1+t^{11}$ for $\SLie(3)$. The two classes of degree $2n+1$ for $\Le(n)$ generalize the two degree-five entries for $\Le(2)$ in Table~\ref{tab:concrete-abs}.

\begin{proof}
For a differential graded $C_\kk$-module $M$ let $\mathcal K(M)=M\otimes\Lambda(h_j:c_j\in R)$ be its Koszul complex. Here $h_j$ has degree $2j-1$ and both weights zero, and $dh_j=c_j$. Sending $h_j$ to the absolute transgression form $\tau_{2j-1}$ of Section~\ref{sec:structure} gives a quasi-isomorphism from $\mathcal K(C_\kk)$ to the absolute complex of $L$. This is the first step in Section~\ref{sec:recover}. It compares the two sides of~\eqref{eq:HS} and uses no restriction on the family, the degree or the weights. In the special case take grade zero on both sides. The functor $\mathcal K$ is exact, so the sequence $0\to C_\kk\to\widetilde C_\kk\to\widetilde C_\kk/C_\kk\to0$ from the proof of Lemma~\ref{lem:localize} gives a long exact sequence
\[
 \cdots\to H^{m-1}(\mathcal K(\widetilde C_\kk))\to H^{m-1}(\mathcal K(\widetilde C_\kk/C_\kk))\to H^m(L)\to H^m(\mathcal K(\widetilde C_\kk))\to\cdots .
\]

Filter $\mathcal K(\widetilde C_\kk)$ by the number of symbols $h_j$. By Lemma~\ref{lem:complement} its first page is the Koszul complex of the $R$-module $R/(c_n)\otimes\Lambda(\omega)$. On this module $c_n$ acts by zero and the other generators form a regular sequence with quotient $\Lambda(\omega)$. The second page is therefore $\Lambda(h_n)\otimes\Lambda(\omega)$. It involves at most one symbol and the higher differentials remove at least two, so they vanish. Thus $H^*(\mathcal K(\widetilde C_\kk))$ has a basis $1,\omega,\kappa,\omega\kappa$, with $\kappa$ of degree $2n-1$ and weight zero.

On $\mathcal K(\widetilde C_\kk/C_\kk)$ use the filtration of Lemma~\ref{lem:localize} by total degree minus the number of $\rho$'s. The $c_j$ contain no $\rho$, so the first page is $\mathcal K(Q_\kk)$ in the same single row and $H^m(\mathcal K(\widetilde C_\kk/C_\kk))=H^{m-n+1}(\mathcal K(Q_\kk))$. By the proof of Theorem~\ref{thm:kernel}, $Q_\kk$ vanishes for $w_2<0$. For $w_2=0$ it has zero differential and is the module $R/(c_j\in R:j\text{ odd})$ on the generator $\varepsilon$ of degree $n$. On this module the odd generators act by zero and the even ones form a regular sequence with quotient $\C$. Hence $H^*(\mathcal K(Q_\kk))_{w_2=0}$ has basis the elements $h_S\varepsilon$, where $S$ runs over the subsets of $O_n$ and $h_S=\prod_{j\in S}h_j$. The corresponding class of $\mathcal K(\widetilde C_\kk/C_\kk)$ has degree $2n-1+\sum_{j\in S}(2j-1)$.

For $w_2<0$ the long exact sequence gives $H^*(L)=H^*(\mathcal K(\widetilde C_\kk))$, with basis $\omega$ and $\omega\kappa$. The second has degree $2n+1$, so that group is a line. It contains the class of the cocycle of Proposition~\ref{prop:cartan-central} restricted to $L$, which is nonzero since it pairs with $Z_{2n+1}$.

Now let $w_2=0$. The classes of $\mathcal K(\widetilde C_\kk)$ are $1$ and $\kappa$, and $\varepsilon$ spans the cohomology of $\mathcal K(\widetilde C_\kk/C_\kk)$ in degree $2n-1$. If $\kappa$ mapped to zero there, then $\varepsilon$ would give a nonzero class in $H^{2n}(L)$, contrary to Theorem~\ref{thm:stability}. Hence $\kappa$ maps to a nonzero multiple of $\varepsilon$. The connecting map is therefore an isomorphism from the span of the $h_S\varepsilon$ with $S\ne\emptyset$ onto the positive-degree part of $H^*(L)_{w_2=0}$, and it raises degree by one. This gives the series.

Finally let $L=\Le(n)$ and $S=\{1\}$. As in the proof of Theorem~\ref{thm:kernel}, a representative of $\varepsilon$ has a lift $\widetilde\varepsilon\in\widetilde C_\kk$ with $d\widetilde\varepsilon=\lambda c_n$ and $\lambda\ne0$. Since $c_1\varepsilon=0$, we can write $c_1\widetilde\varepsilon=d\phi+b'$ with $\phi\in\widetilde C_\kk$ and $b'\in C_\kk$, so $db'=\lambda c_1c_n$. Then $h_1\widetilde\varepsilon-\phi$ lifts $h_1\varepsilon$, and up to signs its differential is $b'-\lambda h_1c_n$. This is a nonzero multiple of $h_1c_n-b$ with $b=b'/\lambda$. Two choices of $b$ differ by a relative cocycle of odd degree and weight zero, which is exact by Theorem~\ref{thm:kernel}.
\end{proof}

\subsection{Finite-rank dimensions}

For Tables~\ref{tab:concrete-rel} and~\ref{tab:concrete-abs} we evaluate the graphs as sums of concrete super-exterior words before computing ranks. In the special cases we impose the marked condition on concrete words as well. This incorporates relations among contractions when $n<M$. The entries are computed modulo $10^9+7$ and $10^9+9$. We specify separately which results have characteristic-zero proofs. In particular, at rank two the two degree-five entries for $\Le$ and $\B$ have different $w_2$ but the same $g$. They must be added when computing the grade-zero dimension (Table~\ref{tab:concrete-abs}).

\begin{table}[ht]
\centering
\caption{Relative Betti numbers at finite rank, computed modulo two primes in grade zero ($q=0$ for $\SM$). For higher degrees at ranks three and four see Proposition~\ref{prop:three}.}
\label{tab:concrete-rel}
\small
\begin{tabular}{@{}lccl@{}}
\toprule
Algebra  &  $p$ ($w_2$)  &  Degrees  &  Betti numbers \\
\midrule
$\B(1), \Le(1)$  &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,1,0,0,0,0]$ \\
$\M(1)$          &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,2,0,2,0,2]$ \\
$\SM(1)$         &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,1,0,1,0,1]$ \\
\midrule
$\B(2)$          &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,1,0,2,0,1]$ \\
                 &  $-1$ ($-2$) &  $1,\ldots,6$ &  $[0,0,0,0,1,0]$ \\
                 &  $-2$ ($-4$) &  $1,\ldots,6$ &  $[0,0,0,0,0,1]$ \\
$\Le(2)$         &  $0$ ($0$)  &  $1,\ldots,8$  &  $[0,1,0,2,0,1,0,2]$ \\
                 &  $-1$ ($-2$) &  $1,\ldots,8$ &  $[0,1,0,1,0,1,0,1]$ \\
$\SB(2)$         &  $0$ ($0$)  &  $1,\ldots,7$  &  $[0,0,0,1,0,0,0]$ \\
                 &  $-1$ ($-2$) &  $1,\ldots,7$ &  $[0,0,0,0,1,0,0]$ \\
$\SLie(2)$       &  $0$ ($0$)  &  $1,\ldots,8$  &  $[0,0,0,1,0,0,0,1]$ \\
                 &  $-1$ ($-2$) &  $1,\ldots,8$ &  $[0,1,0,0,0,0,0,0]$ \\
$\M(2)$          &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,2,0,4,0,5]$ \\
$\SM(2)$         &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,1,0,2,0,1]$ \\
\midrule
$\Le(3)$         &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,1,0,2,0,3]$ \\
                 &  $-1$ ($-2$) &  $1,\ldots,6$ &  $[0,1,0,1,0,2]$ \\
$\SLie(3)$       &  $0$ ($0$)  &  $1,\ldots,6$  &  $[0,0,0,1,0,1]$ \\
                 &  $-1$ ($-2$) &  $1,\ldots,8$ &  $[0,1,0,0,0,1,0,0]$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Absolute Betti numbers at finite rank in grade zero, computed modulo two primes. Each vector begins in degree one. For contact families $w_2=0$. For rank-three degree seven see Proposition~\ref{prop:cartan-central}.}
\label{tab:concrete-abs}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Family & $n = 2$ & $n = 3$ & $n = 4$ \\
\midrule
$\M(n)$           & $[0,0,0,0,1]$ & $[0,0,0,0]$ & $[0,0,0,0]$ \\
$\SM(n)_{q=0}$    & $[0,0,0,0,1]$ & $[0,0,0,0]$ & $[0,0,0]$ \\
$\B(n)_{w_2=0}$   & $[0,0,0,0,1]$ & $[0,0,0,0,0]$ & $[0,0,0,0]$ \\
$\B(n)_{w_2=-2}$  & $[0,0,0,0,1]$ & $[0,0,0,0,0]$ & $[0,0,0,0]$ \\
$\Le(n)_{w_2=0}$  & $[0,0,0,0,1,0]$ & $[0,0,0,0,0]$ & $[0,0,0,0]$ \\
$\Le(n)_{w_2=-2}$ & $[0,1,0,0,1,0,0]$ & $[0,1,0,0,0]$ & $[0,1,0,0]$ \\
$\SB(n)_{g=0,w_2=0}$  & $[0,0,0,0,0]$ & $[0,0,0,0,0]$ & $[0,0,0,0]$ \\
$\SB(n)_{g=0,w_2=-2}$ & $[0,0,0,0,1]$ & $[0,0,0,0,0]$ & $[0,0,0,0]$ \\
$\SLie(n)_{g=0,w_2=0}$ & $[0,0,0,0,0,0,0]$ & $[0,0,0,0,0]$ & $[0,0,0,0]$ \\
$\SLie(n)_{g=0,w_2=-2}$& $[0,1,0,0,1,0,0]$ & $[0,1,0,0,0]$ & $[0,1,0,0]$ \\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\subsection{Rank one from the corrected absolute classes}\label{sec:rankone}

The rank-one absolute calculations of~\cite[\S\S4--7]{Corr} allow us to complete the relative rows of Table~\ref{tab:concrete-rel} in every degree. We give the full rings here, including weights outside the table.

\begin{proposition}\label{prop:one}
For the pairs of Table~\ref{tab:overview} in rank one,
\[
\begin{aligned}
 H^*(\Le(1),\kk)&=\C\oplus\C c_1\oplus\C\omega,\\
 H^*(\B(1),\kk)&=\C\oplus\bigoplus_{m\ge0}\C b_m,
   &\deg b_m&=m+2,\quad w_2(b_m)=-2m,\\
 H^*(\M(1),\kk)&=\C[u,v]/(uv),
   & c_T&=u,\qquad c_1=-u-2v,\\
 H^*(\SM(1),\kk)&\cong\C\oplus s\,\C[s,t],
   &\deg s&=\deg t=1,\quad g(s)=-1,\quad g(t)=1 .
\end{aligned}
\]
Products of positive-degree classes vanish in the first two rings, and $b_0=c_1$. The last ring is a subalgebra of the polynomial ring in two variables, with $c_1$ restricting to $-st$. For $\SB(1),\SLie(1)$ the relative subalgebra $\kk$ is zero and the absolute calculation of~\cite[Proposition~5.1]{Corr} applies.
\end{proposition}
\begin{proof}
Put $E_i=x^iX$ and $V_i=x^i$. In the $\B(1)$ chain blocks of~\cite[\S4.2]{Corr}, taking relative chains deletes $E_1$. For each $m\ge1$ this leaves $V_0^m$, $E_0V_1V_0^{m-1}$ and $E_0E_2V_0^m$. The middle word maps to the first, and the last is a relative cycle since its boundary is vertical. The same last word survives at $m=0$ alongside the unit. For $m>0$ take $b_m$ dual to that cycle. At $m=0$ take $b_0=c_1$, which evaluates to $-2$ on $E_0E_2$. In $\Le(1)$ deleting $V_0$ leaves the unit and the two cycles $E_0V_1,E_0E_2$, dual to $\omega,c_1$ up to scale. In both algebras all positive representatives require the even input $E_0$.

For $\M(1)$ write $\eps[w]$ for the dual of an ordered word with value one on it, without factorials. Put
\[
 u=\eps[X,Tx]+\eps[TX,x],\qquad v=\eps[X,x^2X]+\eps[1,TxX].
\]
The two brackets for $u$ equal $xX+T$ and those for $v$ equal $2xX$. Thus $c_T=u$ and $c_1=-u-2v$. Choose vertical duals $h_u=-\eps[T]$ and $h_v=(\eps[T]-\eps[xX])/2$, so $dh_u=u$ and $dh_v=v$. The corrected absolute representative $\psi$ of~\cite[\S7.1]{Corr} gives a relative primitive directly. In our notation
\[
 b=-\tfrac12\eps[X,TxX,x],\qquad
 h_u v-b=-\eps[X,x^2X,T]+\tfrac12\eps[X,TxX,x]-\eps[T,TxX,1]
 =\tfrac12\psi .
\]
Indeed $b$ is horizontal and has both internal weights zero. Differentiating gives $db=uv$. The factor $1/2$ can also be read off from Kornyak's first cycle $T\wedge(TX)\wedge x-\tfrac12 T\wedge(TxX)\wedge1$, on which $b$ vanishes and $\psi$ takes the value one.

To see that these generators suffice, map the differential graded algebra
$P=\C[u,v]\otimes\Lambda(b)$, $db=uv$, to the relative complex by these forms. Adjoin $h_u,h_v$ to both sides with the indicated differentials, as in Section~\ref{sec:stability}. On the source, substituting $b-h_u v$ for $b$ splits off two acyclic Koszul pairs and leaves the exterior algebra on this closed generator. On the target the extended complex computes absolute cohomology. Since $H^*(\M(1))=\Lambda([\psi])$ by~\cite[Proposition~7.1]{Corr}, the identity above proves that the extended map is a quasi-isomorphism. The same mapping cone argument as in Theorem~\ref{thm:stability} gives a quasi-isomorphism before adjoining the vertical duals. Since $uv$ is a nonzero divisor in the polynomial source, $H^*(P)=\C[u,v]/(uv)$.

For $\SM(1)$ use $E_i=ix^{i-1}T+(2-i)x^iX$, $U=TX$, $V_i=x^i$ as in~\cite[\S6]{Corr}, so $\kk=\C E_1$. The absolute basis of~\cite[Proposition~6.2]{Corr} consists of powers of $\eps[U]$ and the classes of
\[
 \Phi_m=4\eps[E_0 E_2 V_1^m]+\eps[U V_1^{m+1}],\qquad m\ge1.
\]
Every displayed representative is horizontal and invariant. Thus the map from relative to absolute cohomology is onto. In the invariant complex each cochain has a unique decomposition into a relative form and $\eps[E_1]$ times a relative form. The resulting long exact sequence has connecting map multiplication by $d\eps[E_1]=c_1$. Surjectivity therefore gives short exact sequences
\[
 0\longrightarrow H^{k-2}(\SM(1),\kk)
 \xrightarrow{\ c_1\ } H^k(\SM(1),\kk)
 \longrightarrow H^k(\SM(1))\longrightarrow0 .
\]
Consequently the indicated lifts form a free basis over $\C[c_1]$. Restrict to the subalgebra spanned by $E_1,U,V_1$ relative to $E_1$. Its only nonzero bracket is $[U,V_1]=E_1$, so relative cohomology is $\C[s,t]$ with $s,t$ dual to $U,V_1$. The images of $c_1,\eps[U],\Phi_m$ are $-st,s,st^{m+1}/(m+1)!$. Multiplying the basis images by powers of $-st$ gives distinct monomials up to nonzero scalars, exhausting the unit and every monomial divisible by $s$. This proves the last assertion.
\end{proof}

\subsection{Rank-two products}

\begin{proposition}[Relative products in rank two]\label{ex:rings}
For $\Le(2),\B(2),\SM(2)$ the relative Chern subalgebra is
\[
 \C[c_1,c_2]/(c_1c_2).
\]
In $(g,w_2)=(0,0)$ it accounts for all relative classes through degree eight for $\Le(2)$ and degree six for the other two. In $\Le(2)$ the $(0,-2)$ component through degree eight has basis $\omega,\omega c_1,\omega c_1^2,\omega c_1^3$, with $\omega c_2=0$.
\end{proposition}

\begin{proof}
Theorem~\ref{thm:kernel} gives the assertions for $\Le(2)$ and identifies the Chern subalgebra for $\B(2)$. For $\SM(2)$ the relation in Theorem~\ref{thm:contact} reduces to $c_1c_2=0$, and the Chern classes generate the whole relative ring in grade zero.

It remains to show that the Chern classes exhaust bidegree $(0,0)$ for $\B(2)$ through degree six. The relative insertion sequence of Section~\ref{sec:insertion} contains
\[
 H^k_{0,0}(\Le(2),\gl(2)) \longrightarrow
 H^k_{0,0}(\B(2),\gl(2)) \xrightarrow{\iota}
 H^{k-1}_{0,2}(\B(2),\gl(2)).
\]
For $1\le k\le6$ the last group vanishes by the translation bound of~\cite[Lemma~4.5]{Pos} with $d=1$. Its proof uses Lemma~\ref{lem:ss} independently of this proposition. Thus pullback is surjective in these degrees, and its image consists of Chern classes.
\end{proof}

For example, in the weight-zero $\Le(2)$ sequence~\eqref{eq:HS}, $d_2(h_1)=c_1$ leaves $h_1c_2$ in bidegree $(4,1)$. The only possible later incoming differential is $d_4$ from $(0,4)$, where $h_1h_3$ was already killed by $d_2$. This gives the degree-five class in weight zero. For $\SLie(2)$ at $(0,0)$ the relative ring is $\C[c_2]$ by Theorem~\ref{thm:kernel}. Thus $d_4(h_3 c_2)=c_2^2\ne0$, giving $H^7_{0,0}(\SLie(2))=0$.

\subsection{The supported generator}\label{sec:supported}

We record two facts contained in the proof of Theorem~\ref{thm:kernel}, in the notation of Section~\ref{sec:localization}. They are the starting point for the calculations in positive standard degree in~\cite{Pos}.

\begin{proposition}\label{prop:supported}
Let $n\ge2$ and let $L$ be $\Le(n)$ or $\SLie(n)\oplus\C H$. Put
\[
 \tau=\theta_1\cdots\theta_n\,\xi_1^{-1}\cdots\xi_n^{-1},\qquad \varepsilon=\det(S)\,\tau .
\]
\begin{enumerate}
\item The complex $Q_\kk$ vanishes for $w_2<0$. Its part with $w_2=0$ has zero differential and is $\C[S,A]^{\mathrm{GL}(n)}\varepsilon$. There $c_j$ acts by the coefficient of $t^j$ in $\det(I+tSA)$, up to sign. This is zero for odd $j$, and the coefficients with even $j$ are algebraically independent and generate the invariants. The map in~\eqref{eq:short} takes $\varepsilon$ to a nonzero multiple of $c_n$.
\item On the slice $S=I$, $dS=0$ the matrix $\mu$ is skew modulo terms pairing translations with coordinates on cubic functions, and modulo such terms
\[
 d\xi=\mu\xi+\theta,\qquad d\theta=\mu\theta+A\xi,\qquad d\mu=\mu^2-A .
\]
These equations are exact after restriction to functions of degree at most two. The element $\tau$ is then closed and $\mathrm O(n)$-invariant, and it is annihilated by all $\xi_i,\theta_i$. The class $\varepsilon$ restricts to $\tau$, and $c_j$ restricts, modulo the ideal $(\xi,\theta)$, to the coefficient of $t^j$ in $\det(I+tA)$, up to sign.
\end{enumerate}
\end{proposition}
\begin{proof}
The first part was shown for $\Le$ and $\SLie$ in the proof of Theorem~\ref{thm:kernel}. For the second part set $S=I$ in~\eqref{eq:structure} and in $dS=\mu S+S\mu^T$, $d\mu=\mu^2-SA$. The latter two hold for functions of degree at most two. For all of $L$ the only other brackets of standard degree zero pair translations with cubics. We have $\xi_i\tau=\theta_i\tau=0$ since the poles are simple and the $\theta_i$ are odd. In $d\tau$ the terms with $\theta$ or $A\xi$ therefore vanish, as do the off-diagonal entries of $\mu$ and the terms pairing translations with cubics. The diagonal entries of a skew matrix are zero. Thus $\tau$ is closed. It transforms by $\det^{-2}$, which is trivial on $\mathrm O(n)$. The remaining assertions follow by substitution, since the curvature is $SA$ modulo $(\xi,\theta)$, up to sign.
\end{proof}

\subsection{The contact pairs}\label{sec:contact}

In the contact bracket the constant $1$ acts by $2\dd_T$. We first invert its dual coordinate $u$. To recover the contribution at $u=0$ we then use the odd translations $x_i$. The two calculations give polynomial rings on two different stabilizers.

\begin{theorem}[Contact cohomology]\label{thm:contact}
Take $n\ge1$ for $\M(n)$ and $n\ge2$ for $\SM(n)$. Set $c_0=1$ and put
\[
\begin{array}{c|c|c}
 L & P & z\\ \hline
 \M(n)&\C[c_T,c_1,\ldots,c_n]&c_T\\
 \SM(n)&\C[c_1,\ldots,c_n]&-c_1
\end{array}
\qquad
 D_n(z)=\sum_{j=0}^n c_{n-j}z^j .
\]
For $\M(n)$ in all grades and $\SM(n)$ in nonnegative grades, cohomology is concentrated in grade zero. In these sectors
\[
 H^*(L,\kk)=P/(zD_n(z)),\qquad
 H^*(L)=\Lambda(\psi_{2n+1}),\qquad \deg\psi_{2n+1}=2n+1 .
\]
For $\SM(n)$ the relation reduces to $c_1\sum_{j=0}^{n-2}c_{n-j}(-c_1)^j=0$.

For odd $n\ge3$ the sector $q=-1$ of $H^*(\SM(n),\kk)$ is free of rank one over $\C[c_2,\ldots,c_n]$ on a class of degree $(n-1)/2$, annihilated by $c_1$. The two absolute classes $\alpha,\beta$ of Theorem~\ref{thm:SM} exhaust this sector in all degrees.
\end{theorem}

\begin{proof}
For $\M(1)$ use Proposition~\ref{prop:one} and its proof, since $c_T(c_1+c_T)=-2uv$ in that notation. Assume $n\ge2$. Write elements of $\kk$ as $(A,t)$ with $A$ the matrix of Section~\ref{sec:relative} and $t$ the coefficient of $T$, so $t=-\tr A$ for $\SM$. The action on $\langle x_i\rangle$ is $-A^T-tI$ and that on $1$ is $-2t$. Thus $z$ is the curvature for the linear functional $t$ in both cases. We use the connected group $K=\mathrm{GL}(n)\times\C^\times$ for $\M$ and its subgroup $(G,(\det G)^{-1})$ for $\SM$.

Use the total parity convention of Section~\ref{sec:localization} and write $C=C^*(L)$, $B=C[u^{-1}]$, $N=B/C$. The coordinates $u,\xi_i,\theta_i$ are dual to $1,x_i,X_i$. With $\pi$ the projection form let $\chi(A,t)=2t$ be the infinitesimal character on $u$. Then
\[
 \gamma=u^{-1}du-\chi(\pi)\in B_\kk,\qquad d\gamma=2z .
\]
Indeed $\iota_hdu=\chi(h)u$, and $d\pi+\pi\wedge\pi=-R$. The only other contribution to $du$ comes from $[x_i,X_j]=-\delta_{ij}1$, so $u\gamma$ is a nonzero scalar multiple of $\xi^T\theta$. Taking basic parts gives a short exact sequence
\begin{equation}\label{eq:contact-poles}
 0\longrightarrow C_\kk\longrightarrow B_\kk\longrightarrow N_\kk\longrightarrow0 .
\end{equation}
Horizontality just removes the connection variables and invariants are exact. We compute the last two terms for $w_2\le1$, which includes all the stated sectors.

\smallskip
\noindent\emph{The two adjoint differentials.}
On $L$ consider
\[
 d_0=\operatorname{ad}1=2\dd_T,\qquad d_x=\operatorname{ad}x_1=x_1\dd_T-\dd_{X_1}.
\]
Both are acyclic on $\M$, by multiplication by $T/2$ and $-X_1$, respectively. On $\SM$ we claim
\begin{equation}\label{eq:contact-ad}
 H(d_0)=\C X_1\cdots X_n,\qquad H(d_x)=0 .
\end{equation}
Work on polynomials block by block. For the $T$-free functions put $F=\ker\Delta$, $I=\im\Delta$. By~\eqref{eq:Delta-anticomm}, $F/I=\C X_1\cdots X_n$. Projection $f_0+Tf_1\mapsto f_1$ has kernel $F$. Its image consists of $f_1\in F$ with $(1-E)f_1\in I$. Since $I$ is homogeneous and $1-E$ acts on $F/I$ by $1-n\ne0$, this image is exactly $I$. In particular the degree-one terms pose no exception, since $x_i,X_i\in I$ for $n\ge2$. This gives the first assertion.

For $d_x$ the induced operators on $F,I$ are $-\dd_{X_1},\dd_{X_1}$, respectively, with the parity shift on the quotient understood. Put $\Omega=X_2\cdots X_n$. As in Lemma~\ref{lem:complement}, the cohomology on $F$ has basis $x_1^k\Omega$, $k\ge1$. On $I$ the basis is the same with $k\ge0$. Indeed all $X_1$-independent cycles in $F$ lie in $I$, and removing the top monomial from the sources loses exactly the boundary $\Omega$. To lift $x_1^k\Omega$ take
\[
 f_0+Tf_1=\frac{2-n-k}{k+1}x_1^{k+1}X_1\Omega+T x_1^k\Omega .
\]
Its $d_x$ is $(2k+n-1)x_1^{k+1}\Omega/(k+1)$. The connecting map is an isomorphism, proving~\eqref{eq:contact-ad}.

\smallskip
\noindent\emph{The open set $u\ne0$.}
Evaluate at $u=1$, $du=0$. This identifies $B_\kk$ with the basic complex of $C/(u-1,du)$ for the stabilizer of $1$, including invariance under its component group. Its Lie algebra $\mathfrak l_0$ is $\gl(n)$ for $\M$ and $\sll(n)$ for $\SM$, with $t=0$. Indeed $du=0$ solves for the connection coordinate complementary to $\mathfrak l_0$. On horizontal generators evaluation then just drops the powers of $u$. Conversely, for $\M$ take $\mathrm{GL}(n)$-invariants and for $\SM$ take $\mathrm{SL}(n)$-invariants of grade $g=nq$. The power of $u$ restoring invariance is $w_2/2$ for $\M$ and $(w_2+q)/2$ for $\SM$, using the weights before restoration. Integrality is precisely invariance under the remaining component, represented by a group element with scalar coordinate $-1$.

Filter by polynomial degree at least $p$ in the remaining horizontal generators. The grading $\deg+w_2/2$ descends and is strictly positive on them, so the filtration is finite in each such degree. Grade $g$ is preserved. The linear part of the differential is dual, up to convention of signs, to $d_0$ on $L/(\C1+\kk)$, since the linear terms come from inserting $1$ into the bracket. The removed subcomplex has cohomology $\mathfrak l_0$, mapping to zero in $H(d_0)$. Thus the quotient cohomology consists of odd preimages of $\mathfrak l_0$ under $d_0$ and, for $\SM$, the top monomial. These preimages can be chosen equivariantly by reductivity.

Taking the free supercommutative algebra on the dual cohomology and then stabilizer invariants computes the first page, by splitting the linear complex into cohomology and contractible pairs. The preimages give $S(\mathfrak l_0^*)$ before invariants. Its invariant generators are represented by the Chern forms $c_1,\ldots,c_n$ for $\M$ and $c_2,\ldots,c_n$ for $\SM$. Indeed the linear curvature on each preimage $y$ is $[1,y]$ up to a common sign, giving the characteristic coefficients as leading terms. These generators have grade zero. The only other possible generator, dual to the top monomial for $\SM$, has grade $-n$. Hence in nonnegative grades the answer is exactly $P/(z)$.

For $\SM$ in grade $-n$ the top dual occurs once, with leading term before evaluation
\[
 u^{(n-3)/2}(X_1\cdots X_n)^* .
\]
This is allowed precisely for odd $n$. It has degree $(n-1)/2$ and is the lowest class in this grade. All the classes there differ in degree by even integers, so there is no differential. Lifting the lowest class and multiplying by Chern forms gives the asserted free module on the open set, with $z$ acting by zero since $2z=d\gamma$.

\smallskip
\noindent\emph{Poles at $u=0$.}
Adjoin $\eta,\zeta$ as in Lemma~\ref{lem:localize} for the coordinates $\xi_i$, and write $\widetilde N=\widetilde B/\widetilde C$. Then
\[
 N_\kk\longrightarrow\widetilde N_\kk
\]
is a quasi-isomorphism for $w_2\le1$. Apply Lemma~\ref{lem:localize} to $C\hookrightarrow B$ with the representation of $K$ on $\xi$. In the relative-form filtrations for $\widetilde C_\kk/C_\kk$ and $\widetilde B_\kk/B_\kk$ the inclusion splits on the associated graded vector spaces by separating nonnegative and negative powers of $u$. This splitting commutes with the relative de Rham differential, which acts only on the fibre variables. Thus the first page for the quotient $\widetilde N_\kk/N_\kk$ is the cokernel of $(Q_C)_\kk\to(Q_B)_\kk$. Its terms have factors
\[
 u^{-p}\xi_1^{-a_1}\cdots\xi_n^{-a_n},\qquad p,a_i\ge1 .
\]
These have $w_2\ge 2+n$, and only the $n$ exterior generators $\theta_i$ can lower it, by at most $n$. This proves the assertion.

As in Lemma~\ref{lem:complement}, evaluate at $\xi=\eta=e_1$, $d\xi=\zeta=0$. The subgroup $\mathrm{SL}(n)$ acts transitively on the pairs, since one can rescale a vector in a basis of $\ker\eta^T$ to make the completed basis have determinant one. The stabilizer has Lie algebra
\[
 \mathfrak l_x=\{(\operatorname{diag}(-t,B'),t)\in\kk\},
 \qquad B'\in
 \begin{cases}
  \gl(n-1)&(\M),\\
  \sll(n-1)&(\SM).
 \end{cases}
\]
Indeed the two fixed vectors require a block matrix with first entry $-t$, and $t=-\tr A$ then requires $\tr B'=0$ in the special case. The group stabilizers are connected, with blocks $(s^{-1},G')$ and scalar coordinate $s$, where $\det G'=1$ in the special case. Thus for $C^x=C/(\xi-e_1,d\xi)$ we obtain the $\mathfrak l_x$-basic part of $C^x[u^{-1}]/C^x$. Indeed the linear action on the $\xi_i$ has full matrix image in both cases (for $\SM$ the scalar acts by a nonzero multiple of $n-1$). The extra terms of $d\xi$ involving $u$ are horizontal, so elimination works over $\C[u]$ and commutes with passing to principal parts. As before, $d\xi=0$ eliminates the $n$ connection coordinates acting independently on $x_1$ and the $n-1$ free fibre differentials recover the remaining off-diagonal coordinates. Evaluation preserves $\deg+w_2$.

Choose the stabilizer connection as follows. The map $h\mapsto[h,x_1]$ is onto $\langle x_i\rangle$ already on $\sll(n)\subset\ker t$. Choose an $\mathfrak l_x$-stable subspace $\mathfrak m$ there mapping isomorphically onto $\langle x_i\rangle$, using reductivity. The kernel in $\kk$ consists of $\mathfrak l_x$ and the remaining off-diagonal directions, giving
\[
 \kk=\mathfrak l_x\oplus\mathfrak m\oplus\langle x_1X_j:2\le j\le n\rangle .
\]
Both complementary summands lie in $\ker t$. If $\pi_x$ is the projection of $\pi$ onto $\mathfrak l_x$ in this decomposition, then $\chi(\pi)=\chi(\pi_x)$.

On this slice $u\gamma$ is a nonzero multiple of $\theta_1$. Put $E=C^x/(u,du)$, equivalently set $u=\theta_1=0$. Multiplication by $\gamma$ on regular lifts gives a degree-one isomorphism
\begin{equation}\label{eq:contact-residue}
 H^*(E_{\mathfrak l_x})\ \xrightarrow{\ \sim\ }\
 H^{*+1}\big((C^x[u^{-1}]/C^x)_{\mathfrak l_x}\big)
\end{equation}
in the grading $\deg+w_2$. To see this, write horizontal principal parts uniquely as sums of
\[
 u^{-p}a\quad(p\ge1),\qquad u^{-p}\gamma b\quad(p\ge0),
\]
where $a,b$ use the remaining horizontal generators, excluding $u,\theta_1$. Take invariants of each expression, including the character of $u^{-p}$. Filter by $p$ at most a given integer. In differentiating $a,b$, any occurrence of $\theta_1$ contributes a factor $u\gamma$, and $d\gamma$ is regular. Horizontal projection sets $\pi_x=0$, so $du/u=\gamma+\chi(\pi_x)$ projects to $\gamma$ exactly. Differentiating $u^{-p}$ therefore contributes $-p u^{-p}\gamma$ after projection. Consequently on the associated graded for $p>0$ the two copies are paired by $-p$ times the identity. More explicitly, removing $\gamma$ on the second copy and multiplying by $-1/p$, and taking zero on the first, is a contracting homotopy by the derivation rule. At $p=0$ only $\gamma b$ remains, with differential $-\gamma\,db$ modulo regular terms. This proves~\eqref{eq:contact-residue} by induction and passage to the union. The isomorphism respects the action of regular basic forms through restriction to $E$.

\smallskip
\noindent\emph{The stabilizer at $x_1$.}
Filter $E_{\mathfrak l_x}$ by polynomial degree as above. The grading $\deg+w_2$ is positive on the remaining generators except for the exterior $\theta_i$ with $i>1$, so again the filtration is finite in each degree. With $\mathfrak m$ as above, the linear differential is dual to $d_x$ on $L/Z$, where
\[
 Z=\mathfrak l_x\oplus\mathfrak m\oplus\langle x_1,\ldots,x_n\rangle
     \oplus\langle X_1,1\rangle .
\]
Indeed $\xi=e_1$ inserts $x_1$, the equations $d\xi=0$ eliminate the duals of $\mathfrak m$ to first order after setting $u=\theta_1=0$, and horizontality removes the duals of $\mathfrak l_x$. The $n-1$ directions $x_1X_j$ for $j>1$ remain in $L/Z$ and are boundaries there, since $TX_j$ belongs to both algebras and $d_x(TX_j)=x_1X_j$. In $Z$, the differential pairs $\mathfrak m$ with $\langle x_i\rangle$ and sends $X_1$ to $-1$, leaving cohomology $\mathfrak l_x$. By acyclicity of $d_x$ on $L$, the quotient cohomology consists precisely of odd preimages of $\mathfrak l_x$.

The first page is therefore $S(\mathfrak l_x^*)^{\mathfrak l_x}$. Each linear factor has degree two in $\deg+w_2$ since the preimages have $w_2=1$. To evaluate the Chern forms use the projected connection $\pi_x$. The transgression along the segment between the two connections is basic for $\mathfrak l_x$, as in Lemma~\ref{lem:complement}. The linear curvature on the preimages is again the bracket with the inserted element up to sign. Thus on this page the Chern homomorphism is restriction of invariant polynomials to $\mathfrak l_x$. It gives
\[
 \det(I+rA)=(1-rz)\det(I+rB'),\qquad z=t .
\]
The coefficients on $B'$ and $z$ freely generate the invariant ring, omitting the trace of $B'$ for $\SM$. The coefficient of $r^i$ after dividing $\det(I+rA)$ by $1-rz$ is $\sum_{j=0}^i c_{i-j}z^j$. This recovers the coefficients on $B'$ for $i<n$ and gives precisely $D_n(z)=0$ for $i=n$. In the special case the trace equation already holds because $z=-c_1$. Hence the first page is $P/(D_n(z))$, and all its generators lift to cocycles. The relation holds in cohomology itself since the projected curvature takes values in $\mathfrak l_x$. This proves the same presentation for $H^*(E_{\mathfrak l_x})$.

By~\eqref{eq:contact-residue} the cohomology of $\widetilde N_\kk$ is consequently generated by $[\gamma]$ over $P$ with annihilator $(D_n(z))$. Although evaluation used the combined grading, the spanning classes $f[\gamma]$, $f\in P$, all have $(g,w_2)=(0,0)$ before evaluation. Thus every other bidegree of $\widetilde N_\kk$ is acyclic. The comparison above gives the same vanishing for $N_\kk$ when $w_2\le1$, including $q=-1$ for $\SM$.

\smallskip
\noindent\emph{Gluing and absolute cohomology.}
In grade zero the map to $H^*(B_\kk)_{g=0}=P/(z)$ is onto by the Chern forms. The connecting homomorphism in~\eqref{eq:contact-poles} therefore injects the module on $[\gamma]$, taking $f[\gamma]$ to $2zf$. Hence $P$ generates. Any relation restricts to zero on the open set and thus has the form $zf$. By injectivity it vanishes precisely when $f[\gamma]=0$, or equivalently when $D_n(z)$ divides $f$. In the other stated grades the pole term vanishes, giving the relative assertions directly from the open set.

Finally adjoin the exterior transgression generators of Section~\ref{sec:stability} and filter by exterior length. In grade zero the resulting Koszul homology is computed by the two-term free resolution over $P$ with differential multiplication by $zD_n(z)$ of degree $2n+2$. This gives the unit and one class of degree $2n+1$. In grade $-n$ for odd $n$ the resolution instead uses $z$ of degree two, giving classes in degrees $(n-1)/2$ and $(n+1)/2$. Only exterior lengths zero and one occur in either calculation, so there are no further differentials. This proves the theorem.
\end{proof}

\section{Unstable cohomology in finite rank}
\label{sec:unstable}

\subsection{Cartan cycles}

\begin{proposition}\label{prop:cartan-central}
For $n\ge2$ put $\Omega=\sum_i X_i\wedge x_i$ in the quotient by constants. Take an invariant cycle $P_{2n-1}$ representing the primitive generator in degree $2n-1$ of the homology of $\sll(n)$. Then
\[
 Z_{2n+1}=\Omega\wedge P_{2n-1}
\]
is an odd cycle in bidegree $(0,-2)$ for both $\SLie(n)$ and $\Le(n)$. It represents a nonzero homology class in both algebras.
\end{proposition}

\begin{proof}
The brackets $[X_i,x_i]$ vanish in the quotient, so $\dd\Omega=0$. The cross terms with each factor of $P_{2n-1}$ vanish by $\sll(n)$-invariance of $\Omega$. This proves closedness. The extension cocycle and the translation chain satisfy $\omega(\Omega)=n$.

By Theorem~\ref{thm:kernel} there is a relative $b$ with $db=\omega c_n$ for $\Le$. Take the absolute transgression form $\tau_{2n-1}$ of Section~\ref{sec:structure} with $d\tau_{2n-1}=c_n$. Then
\[
 d(\omega\smile\tau_{2n-1}-b)=0,\qquad
 (\omega\smile\tau_{2n-1}-b)(Z_{2n+1})=n\,\tau_{2n-1}(P_{2n-1})\ne0 .
\]
Indeed $b$ vanishes on vertical inputs and $\omega$ must take both translations. The primitive restricts nontrivially to $\sll(n)$. This proves both nonvanishings by restriction.
\end{proof}

At rank two choose $P_3=(yX)\wedge(xX-yY)\wedge(xY)$. The cocycle in~\cite[\S7.2]{Corr} evaluates to $1/2$ on $Z_5$ and to $1$ on Kornyak's primary chain for $a^5_0$~\cite[\S3.1]{K}. Thus the primary chain represents $2[Z_5]$ in the one-dimensional homology block. The cycle labelled (4) in the same example pairs to $-1$ and represents $-2[Z_5]$. The sign matters when normalizing a dual representative.

The rank-one analogue uses the primitive of $\gl(1)$ and gives the cycle for $b^3$ up to sign. In rank three, one can also detect the relative product $\omega c_2$ in $\SLie(3)$ by restriction to $\spe(2)$ on the first two coordinates together with the commuting translations $X_3,x_3$. The two factors restrict respectively to the translation pairing and the nonzero periplectic Chern class. Their product is nonzero by the tensor product decomposition for this direct sum.

\subsection{Lifting through the odd center}

\begin{proposition}\label{prop:central}
For every $n\ge2$ and $m\ge1$ there is a nonzero relative class of degree $2n+m$ and bidegree $(0,-2m)$ in each of $(\B(n),\gl(n))$ and $(\SB(n),\sll(n))$ with leading central term $u^{[m]}c_n$, where $u$ is dual to the central function $1$ and $u^{[m]}=u^m/m!$.
\end{proposition}

\begin{proof}
Split the central extension by the representatives with zero constant term. The relative cochains for $\B(n)$ are those of $\Le(n)$ with a polynomial variable $u$ of degree one and odd parity, $du=\omega$. Start with a relative Chern representative $b_0$ for $c_n$ and solve recursively
\[
 db_j=-\omega b_{j-1},\qquad \deg b_j=2n+j,\qquad (g,w_2)(b_j)=(0,-2j).
\]
The right sides are closed since $\omega^2=0$ by parity. For $j=1$ use $\omega c_n=0$, and for $j\ge2$ use the vanishing of the relative cohomology of $\Le(n)$ for $w_2<-2$, both from Theorem~\ref{thm:kernel}.

With the central variable on the left, $d(u^{[r]})=\omega u^{[r-1]}$ for $r>0$ and $\omega u=-u\omega$. Consequently $\beta_m=\sum_{j=0}^m u^{[m-j]}b_j$ is closed. Insertion of $1$ takes $\beta_m$ to $\pm\beta_{m-1}$ and commutes with restriction to $\SB(n)$. After $m$ insertions we reach $c_n$, which is nonzero for both pairs by Theorem~\ref{thm:stability}. This proves nonvanishing.
\end{proof}

\subsection{An infinite polynomial--exterior subring of \texorpdfstring{$H^*(\SM(3))$}{H*(SM(3))}}

Theorem~\ref{thm:SM} gives two classes in every odd rank $n\ge3$. At $n=3$ the first is a character. This is precisely $\lambda=1$ in the special contact series, where Leites and Shchepochkina~\cite{LS} describe the codimension-one ideal with quotient represented by the top monomial. Here we give explicit representatives and prove that the products persist in every degree.

\begin{theorem}\label{thm:SM3}
Let $\alpha_1 \in C^1_{q=-1}(\SM(3))$ and $\beta_2 \in C^2_{q=-1}(\SM(3))$ be the even cochains
\[
 \alpha_1 = \eps[XYZ],
\]
and $\beta_2$ as follows. In the diagonal block take $T+xX$ together with $yY-xX,zZ-xX$. For the other mixed words use the displayed lifts, taking the pure $T$ directions at cubic degree complementary to the $T$-free kernel in Proposition~\ref{prop:SM-iso}. With these dual coordinates put
\begin{align*}
 \beta_2 &= \eps[XYZ,\, xX + T]
  + \eps[XY,\, TZ] - \eps[XZ,\, TY] + \eps[TX,\, YZ] \\
 &\quad - \eps[TXY - zXYZ,\, Z] + \eps[TXZ + yXYZ,\, Y] + \eps[X,\, TYZ - xXYZ].
\end{align*}
Then $d\alpha_1 = 0$ and $d\beta_2 = 0$, and the classes $[\alpha_1] \in H^1_{q=-1}(\SM(3))$ and $[\beta_2] \in H^2_{q=-1}(\SM(3))$ generate an embedded polynomial--exterior subalgebra
\[
 \C[\beta_2] \otimes \Lambda(\alpha_1) \hookrightarrow H^*(\SM(3); \C).
\]
In particular, $\dim H^{2r}_{q=-r}(\SM(3)) \ge 1$ and $\dim H^{2r+1}_{q=-r-1}(\SM(3)) \ge 1$ for every $r \ge 0$.
\end{theorem}

\begin{proof}
We obtain $\beta_2$ by differentiating the coboundary of $\alpha_1$ at $s=1$ in the family $L(s)$ of Section~\ref{sec:deformations}. Write $G=G_0+TG_1\in L(s)$, so
\[
 \Delta G_1=0,\qquad \Delta G_0=(s-E)G_1 .
\]
For $s$ near $1$ the $X$-degree of $G_1$ is at most two. Indeed its coefficient of $XYZ$ is constant in $x,y,z$ by the first equation and vanishes by the second since $s\ne3$. For $g=g_0+Tg_1\in L(1)$ put
\[
 F_s(g)=g+(s-1)S(g_1),\qquad S(u)=\frac{Hu}{3+a-b}\quad(u\in P_{a,b},\ b\le2).
\]
By Lemma~\ref{lem:SMext}, $\Delta S(g_1)=g_1$. Thus $F_s$ identifies $L(1)$ with $L(s)$, with inverse given by subtracting $(s-1)S(G_1)$. Transport the bracket and differential to $L(1)$ and denote them by $[\, ,\,]_s$ and $d_s$.

Let $I$ extract the coefficient of $XYZ$ at $x=y=z=T=0$, so $I=\alpha_1$ and $I\circ F_s=I$. Only pairs of total $A+C=1$, $B+C=4$ can contribute to $I([f,g]_s)$. Up to super skew-symmetry $f$ is a pure Grassmann monomial of degree $d$ and $G=F_s(g)=G_0+Tg_1$ has $G_0$ linear in $x,y,z$ and $g_1$ pure of degree $r=3-d$ if nonzero. Integration by parts in the odd variables gives
\[
 \begin{aligned}
 I([f,g]_s)
 &= (2-d)I(fg_1)-(-1)^d\sum_i I\big((\dd_{X_i}f)(\dd_{x_i}G_0)\big)\\
 &= (2-d)I(fg_1)+I(f\Delta G_0)
  = (s-1)I(fg_1).
 \end{aligned}
\]
Put $B_s(f,g)=I([f,g]_s)$. Since $B_s=\pm d_s I$, we have $d_s B_s=0$ for every $s$. The calculation gives $B_1=0$, so $d_1 I=0$ and differentiation at $s=1$ gives $d_1 B'_1=0$. The cochain $B'_1$ pairs each nonconstant pure monomial $f$ with the lift whose $T$-coefficient is its complementary monomial, with value $I(fg_1)$. In the stated basis this gives precisely the seven terms of $\beta_2$, normalized by $\beta_2(XY,TZ)=1$.

To detect the products consider the $7$-dimensional subspace
\[
 \mathfrak{a} = \C\cdot XYZ \;\oplus\; \mathrm{span}\{XY, XZ, YZ, TX, TY, TZ\} \subset \SM(3).
\]
Every element of $\mathfrak{a}$ satisfies $(1-E)\dd_T f - \Delta f = 0$ (since $E(X_i) = X_i$ and $\Delta = 0$). Moreover, $\mathfrak{a}$ is abelian since all $x$-derivatives vanish, $\delta(X_i X_j) = 0$, $XYZ \cdot X_k = 0$, and $\{T X_i, T X_j\}_{Mb} = (2-1)(T X_i)X_j + X_i(2-1)(T X_j) = T X_i X_j - T X_i X_j = 0$. Because $XYZ$ is even and $XY, TZ$ are odd, the chains
\[
 z_{2r} = (XY)^r \wedge (TZ)^r \in C_{2r}(\SM(3)), \qquad
 z_{2r+1} = XYZ \wedge (XY)^r \wedge (TZ)^r \in C_{2r+1}(\SM(3))
\]
are cycles for every $r \ge 0$. Since $\beta_2(XY, TZ) = 1$ while $\beta_2$ vanishes on $(XY, XY)$, $(TZ, TZ)$, $(XYZ, XY)$, and $(XYZ, TZ)$, and $\alpha_1$ is supported solely on $XYZ$, the shuffle cup products evaluate to
\[
 \beta_2^r(z_{2r}) = \pm (r!)^2 \neq 0, \qquad
 (\alpha_1 \smile \beta_2^r)(z_{2r+1}) = \pm (r!)^2 \neq 0
\]
for all $r \ge 0$. Since $\alpha_1$ has degree $1$ and even parity, $\alpha_1^2 = 0$, whereas $\beta_2$ has degree $2$ and even parity, generating a polynomial ring.
\end{proof}

\begin{remark}\label{rem:contact-bounds}
These products exhaust the $q\ne0$ cohomology of $\SM(3)$ through degree four. The pairs $(k,q)=(1,-1),(2,-1),(3,-2),(4,-2)$ each have dimension one. In $\SM(2)$ and $\SM(4)$ the $q\ne0$ groups vanish through degrees five and three respectively. Theorems~\ref{thm:SM} and~\ref{thm:contact} together with the boundary ranks in Section~\ref{sec:verification} give these assertions.
\end{remark}

\subsection{Pure Grassmann cochains}

Put $\theta_n=X_1\cdots X_n$ and write $I(u)=\coeff_{\theta_n}u$. For $f,g\in\SB(n)$ the bracket is $(-1)^{p_{\rm fn}(f)}\Delta(fg)$ and cannot contain $\theta_n$. Thus Kornyak's class~\cite[\S4.1]{K}, written $\chi=\eps[\theta_n]$ as in~\cite[\S4.3]{Corr}, is a character of both $\SB(n)$ and $\SLie(n)$. When $n$ is even its powers are nonzero since they pair with repetitions of the Lie-odd element $\theta_n$. For odd $n$, $\chi^2=0$.

The next construction specializes the BV integral cocycle of Qiu and Zabzine~\cite{QZ} to the Lagrangian $x=0$. We work on generating functions including constants. Descent to the quotient requires a separate insertion test.

\begin{lemma}\label{lem:top}
For $k\ge1$ define a cochain on $\SB(n)$ supported on pure Grassmann inputs of degrees $d_i=\deg_X u_i$ by
\[
 F_k(u_1,\ldots,u_k)=(-1)^{\sum_{i=1}^k(i-1)d_i}\,I(u_1\cdots u_k).
\]
It is closed and gives a nonzero class of bidegree $(-n,n-2k)$.
\end{lemma}

\begin{proof}
Swapping neighbors of degrees $d,e$ changes the sign by $(-1)^{de+d+e}=-(-1)^{(d+1)(e+1)}$, as required. A boundary hitting the support has total $x$-degree one. Its inputs consist of $f=\sum_i x_i g_i(X)$ with $\sum_i\dd_{X_i}g_i=0$ and $k$ pure inputs. Only the action of $D_f=\sum_i g_i\dd_{X_i}$ on these inputs contributes. Write $t=|f|$ for the parity of this derivation. In slot $i$ the action sign is $(-1)^{t\sum_{j<i}(d_j+1)}$. The change in the prefactor of $F_k$ contributes $(-1)^{t(i-1)}$. The resulting relative signs are exactly those of the Leibniz rule on the Grassmann product. Up to a common sign the answer is $I(D_f(u_1\cdots u_k))=0$, since integration by parts gives a multiple of $\sum_i\dd_{X_i}g_i$. Finally the chain $\theta_n\wedge 1^{k-1}$ is closed and the pairing is one.
\end{proof}

\begin{theorem}[Odd-rank three-cocycles]\label{thm:Psi-odd}
For odd $n\ge3$ define $\Psi_n$ on $\SLie(n)$ by super skew-symmetry from
\[
 \Psi_n(\theta_n,u,v)=I(uv),\qquad
 \deg_X u\equiv1,\quad \deg_X v\equiv0\pmod2,
\]
on pure monomials with $0<\deg_X u,\deg_X v<n$, and set it to zero off this support. It gives a nonzero class of degree three and bidegree $(-2n,2n-6)$, as does its pullback to $\SB(n)$.
\end{theorem}

\begin{proof}
On $\SB(n)$ form $\chi\smile F_2$. With the shuffle convention of Section~\ref{sec:conventions}, its displayed values are $I(uv)$ since $\theta_n$ is Lie-even and $\deg_X v$ is even. A nonzero evaluation involving $1$ would require two copies of $\theta_n$, which is impossible by super skew-symmetry. Hence the product factors through the quotient, where it equals $\Psi_n$. The quotient map is surjective, so pullback is injective on cochains and closedness follows from Lemma~\ref{lem:top}. Both versions pair to one with the cycle $\theta_n\wedge X_1\wedge (X_2\cdots X_n)$. There are $2^{n-1}-1$ supported basis words, one per proper odd subset.
\end{proof}

\begin{corollary}
For every $r\ge1$ and $m\ge0$,
\[
 \dim H^{r+m}_{-2r,-2m}(\SB(2))=1,\qquad
 \dim H^{1+m}_{-3,1-2m}(\SB(3))=1 .
\]
\end{corollary}

\begin{proof}
Both blocks have $A=0$, so no nonzero coboundary can be supported there. For rank two, $\chi^{r-1}F_{m+1}$ pairs nontrivially with $\theta_2^r\wedge1^m$, since all factors in the chain are Lie-odd and the contributing shuffles have the same sign. For rank three use $F_{m+1}$.

For the upper bounds it suffices to consider invariant cochains. In rank two, equal multiplicities of $X,Y$ and the prohibition on repeating a Lie-even input leave only $\theta_2^r1^m$ and $X\wedge Y\wedge\theta_2^{r-1}1^{m-1}$, writing powers for chain products and omitting negative exponents. Applying $\dd_X$ to $X\wedge\theta_2^r1^{m-1}$ relates the two values with nonzero coefficients of magnitudes $1,r$. This action is a cocycle condition since $\dd_X$ is the bracket with $x$ on pure inputs. In rank three each variable occurs once. Up to changing coordinates the only types are $\theta_3 1^m$, $X\wedge(YZ)1^{m-1}$ and $X\wedge Y\wedge Z\,1^{m-2}$. Signed permutations of determinant one relate all choices of a given type. Applying $\dd_X$ to $X\wedge\theta_3 1^{m-1}$ and to $X\wedge Y\wedge(XZ)1^{m-2}$ relates consecutive types with coefficients of magnitude one whenever both occur. Thus one value determines each cocycle.
\end{proof}

\begin{remark}
At $n=4$ the block $H^4_{-8,0}(\SLie(4))$ is a line by Corollary~\ref{cor:pure} with $r=2$, since the coefficient of $t^4$ in $t^2/(1-t^2)$ is one. The next proposition gives an explicit generator and extends the construction to every even rank.
\end{remark}

\begin{proposition}[Even-rank four-cocycles]\label{prop:even-pure}
For every even $n\ge4$ the cochain
\[
 F_2\smile F_2-2F_1\smile F_3
\]
on $\SB(n)$ descends to a nonzero class $[\Xi_n]\in H^4_{-2n,\,2n-8}(\SLie(n))$. In particular $\Xi_4$ spans the line in the preceding remark.
\end{proposition}

\begin{proof}
Let $\iota$ insert the central function $1$ in the first slot. For $j\ge2$,
$\iota F_j=(-1)^n F_{j-1}$ by Lemma~\ref{lem:top}, and $\iota F_1=0$.
In the shuffle product the sign for passing the inserted argument across a homogeneous cochain $\alpha$ of degree $a$ and parity $|\alpha|$ is $(-1)^{a+|\alpha|}$, since $1$ is Lie-odd. The parity of $F_j$ is $(n+j)\bmod 2$. For even $n$ it follows that
\[
 \iota(F_2\smile F_2)=2F_1\smile F_2,\qquad
 \iota(F_1\smile F_3)=F_1\smile F_2.
\]
Thus the indicated closed combination vanishes whenever any input is constant. It therefore defines a cocycle $\Xi_n$ on the quotient.

Write $U_i=\prod_{j\ne i}X_j$ in increasing order. The pure word
$X_1\wedge U_1\wedge X_2\wedge U_2$ is a cycle. All four entries are Lie-even, and none is $\theta_n$. Only the two complementary pairs $(X_i,U_i)$ contribute to $F_2^2$. The two orders of these pairs have the same sign, so the pairing with $\Xi_n$ has magnitude two. This proves nonvanishing.
\end{proof}

\subsection{The pure Grassmann rings in small ranks}

Put
\[
 \mathcal P_n=\C\oplus\bigoplus_{r,k\ge1}H^k_{-rn,rn-2k}(\SLie(n)),
 \qquad U_n=\Pi(\Lambda(X_1,\ldots,X_n)/\C1).
\]
Here $\Pi$ reverses parity. These blocks force total $x$-degree zero. Every word is a cycle, and the incoming boundaries have one input linear in $x$. As in Lemma~\ref{lem:top} this identifies
\[
 \mathcal P_n=(\Lambda_s^*U_n^*)^{\mathfrak d_n},\qquad
 \mathfrak d_n=\left\{\sum_i g_i(X)\dd_{X_i}:\sum_i\dd_{X_i}g_i=0\right\}.
\]
Indeed each derivation comes from $\sum x_i g_i$ and acts modulo constants. Traceless linear invariance forces total $X$-degree divisible by $n$.

\begin{theorem}\label{thm:smallpure}
In rank three $\mathcal P_3=\C\oplus\C\chi\oplus\C\Psi_3$, with all positive-degree products zero. In rank four,
\[
 \mathcal P_4\cong\C[\chi,\Xi_4,D_3]/(D_3^2-\Xi_4^3),
 \qquad D_3=F_2^3-3F_1F_2F_3+3F_1^2F_4 .
\]
The three generators have $(r,k)=(1,1),(2,4),(3,6)$, respectively. All classes in both ranks descend from polynomials killed by insertion.
\end{theorem}
\begin{proof}
In rank three, with $i$ singleton and $j$ doubleton inputs, the traceless invariants are dual to the trivial summands of $\Lambda^i V\otimes S^j V^*$, with at most one extra $\theta_3$. Thus $(i,j)=(0,0),(1,1),(3,0)$ are the only possibilities, each of multiplicity one. The degree-two pairing is excluded by applying $\dd_{X_1}$ to $(X_1,\theta_3)$ modulo constants. The singleton volume is excluded by applying it to $(X_1,X_1X_2,X_3)$, also with $\theta_3$ appended. The extra term in the latter test has $(i,j)=(2,2)$ and vanishes. The surviving pairing with $\theta_3$ is $\Psi_3$.

In rank four regard a pure form as a polynomial on the parity shift of $U_4$, evaluated on a universal even Grassmann function $S$ modulo constants. More explicitly, use an independent coefficient of parity $|J|\bmod2$ for each nonempty monomial $X_J$. Moving the coefficients past the arguments with the super sign and evaluating a $k$-form diagonally with divisor $k!$ recovers its coordinates by polarization. In this description invariance means invariance under divergence-free changes of the odd variables, with odd parameters for odd derivations. On the purely even coefficient slice
\[
 S=q+d\theta_4,\qquad q=\sum_{i<j}q_{ij}X_iX_j,\qquad
 p=I(q^2/2)
\]
the shuffle product is ordinary multiplication, since all the inputs are Lie-odd. The restrictions of $F_1,F_2,F_j$ for $j\ge3$, evaluated before quotienting by constants, are $d,p,0$ respectively.

Restriction of invariants to this slice is injective. To see this, invert $p$ and let $J$ be the nilpotent ideal generated by the odd coefficients of the linear and cubic terms. Modulo $J$ we are already on the slice. At each order $J^a/J^{a+1}$, translations of the odd variables eliminate the linear part because the quadratic form is nonsingular. Their action on the top term may change the cubic part. Divergence-free fields with quadratic coefficients eliminate this remaining cubic part without changing the linear one. Indeed in coordinates with $q=X_1X_2+X_3X_4$, the field $X_1X_2\dd_{X_3}$ gives $X_1X_2X_4$, and exchanging indices within pairs and exchanging pairs gives all four cubics. This surjectivity holds over the fraction field of the even coefficients, which suffices since the polynomial superalgebra is free over its even coefficient ring. The changes used at each step are exponentials of derivations with coefficients in $J^a$, and the process terminates. Thus a vanishing restriction forces the original polynomial to vanish.

By $\mathrm{SL}(4)$-invariance the restriction belongs to $\C[d,p]$. Indeed nonsingular alternating forms of a given Pfaffian form one orbit, and $q=X_1X_2+pX_3X_4$ gives polynomial representatives. Insertion kills $D_3$ by the rule in Proposition~\ref{prop:even-pure}. Hence the image contains $d,p^2,p^3$. It remains to exclude $f(d)p$ for a nonzero polynomial $f$.

Take independent odd parameters $\xi,\eta$ and
\[
 S=uX_1X_2+vX_3X_4+d\theta_4+\xi X_1+\eta X_2 .
\]
Translate $X_1\mapsto X_1-\eta/u$, $X_2\mapsto X_2+\xi/u$ to eliminate the linear terms. This introduces a constant $c=-\xi\eta/u$. The remaining cubic terms can be removed by the quadratic fields above, which introduce no constants. Both $I(S)$ and $I(S^2/2)$ are preserved before removing the constant by divergence-free integration by parts. Thus after dropping $c$ the new slice coordinates are $d$ and $uv-cd$. The coefficient of $\xi\eta$ in $f(d)(uv-cd)$ would have a pole at $u=0$. A polynomial invariant cannot have this coefficient. Therefore the image is exactly $\C[d,p^2,p^3]$. Reducing powers of $p^3$ to exponent at most one proves that the displayed relation generates the kernel.
\end{proof}

\subsection{The special Buttin rings in grade zero at rank two}

\begin{theorem}\label{thm:special-two}
For $L=\SLie(2),\SB(2)$ and $W=w_2>0$ with $g\le W$,
\[
 H^*_{g,W}(L,\sll(2))=H^*_{g,W}(L)=0 .
\]
In grade zero the full relative rings are
\[
\begin{aligned}
 H^*_{g=0}(\SLie(2),\sll(2))&=\C[c_2]\oplus\C\omega,
       & c_2\omega&=\omega^2=0,\\
 H^*_{g=0}(\SB(2),\sll(2))&\cong\C\oplus c_2\C[c_2,u],
       & (\deg u,w_2(u))&=(1,-2).
\end{aligned}
\]
The second is a subring of a polynomial ring under restriction to the quadratics and the center. In particular $u$ alone does not represent a class. In absolute grade-zero cohomology the positive-degree products are zero for both algebras. For $\SLie(2)$ the positive-degree basis consists of $\omega$ and the degree-five Cartan class. For $\SB(2)$ it consists of one class of degree $4+m$ and standard degree $-2m$ for each $m\ge1$.
\end{theorem}

\begin{proof}
Put $T_0=X_1X_2$ and let $f$ run over the nonconstant monomials in $x_1,x_2$. A homogeneous basis of $\SLie(2)$ consists of $T_0$, the functions $f$ and the fields
\[
 D_f=\{T_0,f\}_{Bb}=(\dd_{x_1}f)X_2-(\dd_{x_2}f)X_1.
\]
Indeed the divergence condition on the coefficient of $X_1X_2$ makes it constant. On the terms linear in $X$ it gives exactly the integrability condition for this expression, with potential unique modulo constants. For $\SB(2)$ add $1$. The $D_f$ with $\deg_x f=2$ span $\sll(2)$. The map $f\mapsto D_f$ is equivariant since $T_0$ is invariant, and $\{T_0,D_f\}_{Bb}=0$.

Use the total parity convention of Section~\ref{sec:localization}. Denote the coordinates dual to $T_0,f,D_f$ by $\chi,z_f,\eta_f$, respectively. The first two types are even and the last is odd. Include $z_1=u$ for $\SB(2)$. On a monomial let $a$ be the exponent of $\chi$ and $b$ the total number of $z$ factors, including $u$. Its weights satisfy
\[
 W-g=2(a-b).
\]
Thus for $W\ge g$ every monomial is uniquely $\chi^{(W-g)/2}$ times a monomial in $y_f=\chi z_f$ and $\eta_f$, with $y_1=\chi u$ allowed for $\SB(2)$. If $W-g$ is odd the block is empty. For the relative complex omit the $\eta_f$ with $\deg_x f=2$ and take $\sll(2)$-invariants.

Filter by at least a given number of $y$ and $\eta$ factors, a finite filtration in each cohomological degree. Since $d\chi=0$, the only terms preserving this number come from brackets with $T_0$. With a choice of sign on the $\eta_f$ the leading differential is
\[
 d_0\eta_f=y_f,\qquad d_0 y_f=0.
\]
All other terms replace one factor by two. Let $h$ be the odd derivation taking $y_f$ to $\eta_f$ on the paired variables and zero on all other generators. Then $d_0h+hd_0$ counts paired factors. The homotopy preserves both weights and commutes with $\sll(2)$, so it works also on the invariant subspace. Thus only unpaired variables can contribute, namely $y_1$ when present and, in the relative case, the $y_f$ for quadratic $f$. Their standard degrees are $-2$ and zero, respectively, and $\chi$ has standard degree zero. This proves the vanishing.

In grade zero Theorem~\ref{thm:kernel} now gives the relative ring for $\SLie(2)$. Filter the relative complex for $\SB(2)$ by degree at most $m$ in $u$. The first page is the quotient's relative ring tensored with $\C[u]$, and $d_1u=\omega$. Thus $u^m$ maps to a nonzero multiple of $u^{m-1}\omega$ for $m\ge1$, leaving the unit and the monomials $u^m c_2^j$ with $m\ge0$, $j\ge1$. Each standard degree has only one remaining column.

For the products restrict to $\spe(2)\oplus\C1$ relative to $\sll(2)$. By Theorem~\ref{thm:embeddings} the target in grade zero is $\C[c_2,u]$. The lift in Proposition~\ref{prop:central} restricts to $u^{[m]}c_2$ since all lower coefficients have negative standard degree and the quadratics have degree zero in that grading. Multiplication by $c_2^{j-1}$ therefore detects every remaining line, proving the ring identification.

Finally Corollary~\ref{cor:absolute} gives the absolute answer for $\SLie(2)$. For $\SB(2)$ the only exterior symbol in Section~\ref{sec:recover} has differential $c_2$. Multiplication by $c_2$ is injective on the relative ring, so the absolute ring is its quotient by the principal ideal generated by $c_2$ in that subring. The elements $c_2u^m$ with $m\ge1$ survive and their pairwise products vanish.
\end{proof}

\section{Computational methods}\label{sec:verification}

\emph{The contact bounds in Remark~\ref{rem:contact-bounds}.}
Theorem~\ref{thm:contact} settles $q>0$ and, at rank three, $q=-1$. Theorem~\ref{thm:SM} settles degrees through $n$, including the entire range in question at rank four. By Proposition~\ref{prop:SM-iso} every input has $b+c\le n$. Thus~\eqref{eq:SM-selection} gives $k-(n+1)q/2\le nk$. At rank two $q$ is even, leaving only $q=-2$ in degrees three to five among negative grades. At rank three in degree four, $q=-4$ forces $A+C=0$ and $B+C=12$, hence four copies of the Lie-even $XYZ$. This leaves $q=-2,-3$ to check.

Take a rational basis of the divergence kernel by row reduction in each weight space. By Cartan homotopy we need only the $N_k$ ordered super-exterior words satisfying~\eqref{eq:SM-selection} with $\sum(\alpha_i-\beta_i)=q$ for every $i$, summing over the inputs. Expand the brackets in this basis and use the boundary formula in the proof of Theorem~\ref{thm:graph-bicomplex}. All denominators are invertible modulo $10^9+7$, so the modular ranks $r_j$ of $\dd_j$ bound the rational ranks from below.
\[
\begin{array}{rrr|rrr|r}
 n&q&k&N_k&r_k&r_{k+1}&N_k-r_k-r_{k+1}\\ \hline
 2&-2&3&2&0&2&0\\
 2&-2&4&22&2&20&0\\
 2&-2&5&135&20&115&0\\
 3&-2&4&240&11&228&1\\
 3&-3&4&3&0&3&0
\end{array}
\]
The last column bounds the cohomology dimensions from above. The class $\beta_2^2$ of Theorem~\ref{thm:SM3} attains the only positive bound.

\emph{Graph calculations and characters.}
Tables~\ref{tab:concrete-rel} and~\ref{tab:concrete-abs} use Section~\ref{sec:graphs} modulo two primes. When the chain spaces are themselves images or kernels, agreement at both primes alone does not certify the dimensions over $\Q$.

To check Proposition~\ref{prop:three} independently, count relative invariant chains by Weyl's character formula. For each allowed monomial of weight $\mu=\beta-\alpha$ put $y=t u^a v^b z^\mu$ and take the factor $1+y$ for a Lie-even input and $(1-y)^{-1}$ for a Lie-odd input. Multiply the factors by $\prod_{i<j}(1-z_i/z_j)$ and extract the coefficient of $t^k u^M v^M z^0$, where $M=k+w_2/2$. This gives the exact chain dimension. Modular ranks of the evaluated integral boundaries give lower bounds over $\Q$. The ancillary files include the Python verifier for Remark~\ref{rem:contact-bounds} and the graph rank logs.

\section{Open problems}\label{sec:open}

\subsection*{1. The first degrees beyond vanishing}

For the four Buttin families in Theorem~\ref{thm:stability}, determine the first nonzero groups above the stated ranges, including their weights. Theorem~\ref{thm:contact} settles this question for both contact families in the sectors of that theorem. For $\SM(n)$ with $n\ge2$ the remaining sectors have $q\le-2$, where the simultaneous poles in $u,\xi$ can contribute. For the two quotients by constants Corollary~\ref{cor:absolute} gives the absolute groups with $w_2\le0$, in grade zero for $\SLie(n)$. The first of them are in degree $2n+1$. They are the Cartan class of Proposition~\ref{prop:cartan-central} in bidegree $(0,-2)$ and, for $\Le(n)$, one class in bidegree $(0,0)$. In rank two Theorem~\ref{thm:special-two} settles the entire grade-zero question for the special Buttin pair and its quotient. The sequel~\cite{Pos} excludes several positive standard degrees at degree $2n+1$ in grade zero. The remaining ones are open, as are the nonzero grades of $\SLie(n)$. In positive grade Kornyak's $\delta\in H^6_{g=4}(\SLie(2))$~\cite{K03} suggests asking when the first such class occurs as a function of rank.

\subsection*{2. Pure Grassmann classes above the rank}

Let $\mathcal F_n$ be the algebra of cocycles generated by all $F_j$ on $\SB(n)$. Does $\ker(\iota|_{\mathcal F_n})$ descend onto $\mathcal P_n$ for $n\ge5$ and $k>n$? Determine the relations or find the first missing invariants. Corollary~\ref{cor:pure} and Theorem~\ref{thm:smallpure} settle the preceding ranges for $n\ge3$. At even rank the formal insertion operator on the commuting generators is a Weitzenb\"ock derivation on every finite initial segment, as in the theory of seminvariants~\cite{Bed}. The rank-four relation shows why one must also account for the kernel of evaluation on actual Grassmann inputs.

\end{document}